\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\newcommand{\figexK}{5}\newcommand{\figexF}{3}\newcommand{\figexFstar}{5}\newcommand{\figexNconf}{116}

\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\stt}{\mathrm{stt}}
\newcommand{\sst}{\mathrm{sst}}
\newcommand{\Nstt}{N_{\stt}}
\newcommand{\Nsst}{N_{\sst}}
\newcommand{\dg}{d_\gamma}

\title{Two-dimensional locally causal dynamical triangulations\\ on a causal diamond: transversal structures,\\ space--time duality and Liouville quantum gravity}
\author{Beno\^{\i}t Vignali\\ \small Independent researcher, France\\ \small ORCID 0009-0007-3541-4077}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Locally causal dynamical triangulations (LCDT), introduced by Jordan and Loll and studied in two dimensions by Loll and Ruijl, relax causal dynamical triangulations (CDT): the light-cone structure is imposed only locally, and there is no global time foliation. On a causal diamond, LCDT configurations are the triangulated transversal structures of combinatorics, a link noted by Narmanli. By Euler's formula, which on the diamond replaces the incidence relations of Loll and Ruijl, at fixed number of vertices the action reduces, for every asymmetry parameter $1/4<\alpha<4$, to a fugacity $\mu$ per face of the timelike skeleton. The exchange of space and time, which in Lorentzian signature is Jia's symmetry $g\mapsto-g$, becomes on the diamond an exact duality $(\alpha,\lambda)\leftrightarrow(1/\alpha,\alpha\lambda)$, realised by the quarter-turn of transversal structures.
Through the walk encoding of Kenyon, Miller, Sheffield and Wilson, as specialised to transversal structures by Fusy, Narmanli and Schaeffer, we obtain the mating-of-trees correlation $\rho(\alpha)$, hence a Liouville parameter $\gamma(\alpha)$, in exact parametric form. Along the critical line, $\gamma^2$ is maximal at the self-dual point $\alpha=1$, where it equals $(4/\pi)\arccos(7/8)\approx0.643$, the value implied by the asymptotics of Fusy, Narmanli and Schaeffer; it tends to $0$ at the two ends, where the model degenerates. Known theorems then imply, for every $\mu>0$ and hence along the critical line, that the timelike skeleton converges in the peanosphere sense, and that the infinite-volume model defined by the bi-infinite walk has ball-volume exponent $d_{\gamma}>2$, so that it is not in the universality class of CDT.
In an exploratory numerical study, exact sampling (up to a tested truncation) of maps with up to $1.3\cdot10^5$ vertices gives distance exponents $2.62$, $2.50$ and $2.40$ (graph distance) at $\mu=1$, $20$ and $100$, with ranges $2.55$--$2.70$, $2.48$--$2.57$ and $2.39$--$2.46$ over 60 analysis variants; their identification with $d_\gamma$ is conjectural. They decrease with $\mu$, in the direction predicted by $\gamma(\mu)$: a paired estimator puts each step, from $\mu=1$ to $20$ and from $20$ to $100$, at least 12 statistical standard errors from zero, for graph and dual distances. But they vary less with $\mu$ than the values of $d_\gamma$ measured by Barkley and Budd imply, by $3.4$ (graph distance) and $7.7$ (dual distance) statistical standard errors from $\mu=1$ to $100$, which points to finite-size effects that these sizes do not control.
\end{abstract}

\section{Introduction}

In two dimensions, CDT is exactly solvable \cite{AL98} and lies in a different universality class from Euclidean dynamical triangulations (DT). Its geometry has Hausdorff dimension 2, almost surely for the uniform infinite causal triangulation \cite[Thm~3]{DJW10}, while DT with no matter gives Liouville quantum gravity (LQG) with $\gamma=\sqrt{8/3}$ and dimension 4 (see \cite{DG20} and references therein). LCDT, or CDT without preferred foliation, was introduced by Jordan and Loll \cite{JL13a,JL13b}; in it every vertex carries one past and one future light cone, but there is no global time slicing. Loll and Ruijl \cite{LR15} formulated and simulated the two-dimensional model, to see what happens between CDT and DT when causality is imposed only locally. On the torus, closed timelike curves are allowed globally and occur.

They simulated the model on a torus at $\alpha=1$ and measured $d_H=2.71\pm0.2$ and $d_s\approx1.99$, which they read as numerical evidence for ``a new universality class of two-dimensional quantum gravity theories, inequivalent to both Euclidean and Causal Dynamical Triangulations'' \cite[abstract]{LR15}. Two questions were left open: an analytic solution, and the dependence on the asymmetry $\alpha$ between space- and timelike edge lengths, including the passage from CDT to LCDT. The first, as the way to establish the equivalence or otherwise of LCDT with CDT, is still listed as not achieved in the review \cite[p.~18]{Lol20}.

On the causal diamond, this note identifies, as an exact function of $\alpha$, the $\gamma$-LQG universality class of the model in the sense of \S\ref{sec:limits}: peanosphere convergence of its timelike skeleton, and the ball-volume exponent of its walk-encoded infinite-volume version. This addresses the first question at the level of universality classes, not as an exact solution in the sense of two-dimensional CDT, and gives a partial answer to the $\alpha$-dependence part of the second, on the diamond and at the critical coupling of \S\ref{sec:walk}. The CDT end cannot be addressed on the diamond, where it degenerates (\S\ref{sec:walk}). The steps are as follows.
\begin{enumerate}[leftmargin=*]
\item LCDT configurations of the diamond with $k\ge1$ inner vertices are triangulated transversal structures (\S\ref{sec:dict}). Narmanli's thesis \cite{Nar22} notes that the local rules are very similar to those of transversal structures. We prove the bijection on the diamond, with its boundary conditions, and check it exhaustively for $k\le6$.
\item At fixed number of vertices the number of triangles is fixed, so the Loll--Ruijl action depends on a configuration only through the number of stt triangles (on the torus, this follows from the incidence relations \cite[eq.~(5)]{LR15}), which is twice the number $F$ of faces of the timelike skeleton. LCDT is therefore the model of transversal structures with a fugacity $\mu$ per red face (\S\ref{sec:weight}). The space--time exchange becomes an exact duality $\mu\leftrightarrow1/\mu$, i.e.\ $(\alpha,\lambda)\leftrightarrow(1/\alpha,\alpha\lambda)$ (\S\ref{sec:duality}). It is the Euclidean, diamond form of the symmetry noted in \cite{LR15} on the torus and explained by Jia's $g\mapsto-g$ \cite{Jia21}.
\item The KMSW encoding \cite{KMSW19}, specialised to transversal structures in \cite{FNS24}, turns the timelike skeleton into an i.i.d.\ walk with exponential tails. Its correlation $\rho(\mu)$ and the critical relation $\mu=G(\mu)^{1-r(\alpha)}$ are explicit, so $\gamma(\alpha)$ has an exact parametric form (\S\ref{sec:walk}).
\item Peanosphere convergence of the timelike skeleton, and the ball-volume exponent $\dg$ of the walk-encoded infinite-volume model, then follow from existing theorems once their hypotheses are checked, for every $\mu>0$ and hence along the critical line (\S\ref{sec:limits}).
\item In an exploratory numerical study, exact samples up to $1.3\cdot10^5$ vertices at $\mu=1$, $20$ and $100$ give distance exponents in the predicted order, with primary estimates within $0.05$ of the numerical estimates of $\dg$ \cite{BB19}; the differences between values of $\mu$ come out smaller than predicted, which points to finite-size effects that these sizes do not control (\S\ref{sec:num}).
\end{enumerate}
The picture that emerges is the following. On the diamond and for $1/4<\alpha<4$, two-dimensional LCDT at its critical coupling (\S\ref{sec:walk}) is a continuous line of models whose timelike skeletons lie in $\gamma$-LQG universality classes, in the sense of \S\ref{sec:limits}. The line is symmetric under $\alpha\leftrightarrow1/\alpha$, and $\gamma$, hence the central charge $c$, is largest at the self-dual point $\alpha=1$, where $\gamma^2=(4/\pi)\arccos(7/8)$. Other one-parameter families of decorated maps with a varying $\gamma$ are known, for instance bipolar orientations with biased face weights \cite[Remark~7]{KMSW19}, spanning-tree-decorated maps with bending energy, which reach small $\gamma$ \cite{GKMW18}, and the face-weighted transversal structures of \cite{FNS24}. Here the parameter is the physical asymmetry $\alpha$, and the family carries the space--time duality. $\gamma$ tends to $0$ only at the endpoints, where the model degenerates: at fixed volume it concentrates on a single configuration, which for $\alpha\to1/4$ is the only CDT-type configuration of the diamond, a single spacelike slice (\S\ref{sec:walk}).

\paragraph{Credit.} That LCDT configurations have a description ``very similar'' to triangulated transversal structures, with the four groups of edges read as the light cone, is noted in \cite[pp.~14 and 34]{Nar22} (our translation). That a triangulation of the 4-gon carries a transversal structure if and only if it has no separating triangle is known \cite[Prop.~9]{Nar22}, recalling \cite[Prop.~1.12]{Fus07}; the structure ``has been introduced by Xin He under the name of regular edge-labelling'' \cite[abstract]{Fus09}, and \cite[Remark~2]{FNS24} credit the existence part to \cite{He93}. Fusy, Narmanli and Schaeffer \cite{FNS24} encode transversal structures by walks, count them ``with $m$ red edges and $n+4$ vertices'' \cite[Thm~3.1]{FNS24}, introduce the grouping of steps used in \S\ref{sec:limits}, and compute the counting exponent of transversal structures and of a family weighted by a parameter $v$ per quadrangular face, with its KPZ reading $c(v)$. Since the number of timelike faces is the number of inner red edges minus $k-1$ (\S\ref{sec:duality}), the fixed-$k$ LCDT partition function is, up to a factor fixed by $k$, the face polynomial $P_k(\mu)$ of \S\ref{sec:duality}, a specialisation of their bivariate count. At $\alpha=1$, our $G=27/2$, $\rho=-7/8$ and $c\approx-25.3$ follow directly from \cite[Thm~4.3]{FNS24}. Their parameter $v$ is not exchanged by the red/blue (space--time) symmetry, so their family has no distinguished self-dual point. Their introduction already lists \cite{LR15} among the connections of plane maps with constrained orientations to theoretical physics \cite[\S1]{FNS24}. Face-weighted bipolar orientations were treated by the same walk methods in \cite{BMFR20}. What is new here is the identification of the LCDT action with the weight $\mu^F$, with $\mu=\mu(\alpha,\lambda)$ given by \eqref{eq:mu}, which is elementary once Lemma~\ref{lem:faces}, the timelike counterpart of the bubbles of \cite{LR15}, is noted, and the $\alpha$-line, the duality on the diamond, the parametric $\rho(\alpha)$ with its maximum at $\alpha=1$ and its degenerate ends, the application of \cite{GHS20,DG20} to this family, with the consequence that it is not in the CDT universality class, and the numerical study of LCDT.

\section{LCDT configurations are triangulated transversal structures}\label{sec:dict}

\paragraph{LCDT \cite{JL13a,LR15}.} A configuration is a triangulation whose edges are labelled timelike (t) or spacelike (s). Every triangle is of type stt or sst, and each timelike edge carries an orientation, read as pointing to the future: at a vertex, a timelike edge is \emph{future} if it leaves the vertex and \emph{past} if it enters it. Each interior vertex sees, in cyclic order, four non-empty groups of edges: future timelike, spacelike, past timelike, spacelike.

We work on the causal diamond: a disk bounded by four timelike edges $S\to W\to N$ and $S\to E\to N$, where $S$ and $N$ are the past and future tips, drawn with $S$ at the bottom, $W$ on the left, $N$ at the top and $E$ on the right. The boundary condition is the following. $S$ has only future timelike edges and $N$ only past timelike edges. At $W$ and $E$ the two boundary edges are the whole future and past cones, so every interior edge at $W$ or $E$ is spacelike. This is the discrete form of a causal diamond, the intersection of the future of $S$ with the past of $N$. We require simplicial triangulations (no loops and no multiple edges), the usual convention, consistent with the manifold conditions of \cite[fn.~1]{LR15}. The Euclideanised weight is
\begin{equation}\label{eq:LR}
Z=\sum_T\frac{1}{C_T}\exp\!\big(-\lambda a^2(c_1\Nstt+c_2\Nsst)\big),\qquad c_1=\tfrac{\sqrt{4\alpha-1}}{4},\quad c_2=\tfrac{\sqrt{\alpha(4-\alpha)}}{4},\quad \tfrac14<\alpha<4.
\end{equation}
This is \cite[eq.~(4)]{LR15}, with $C_T=1$ for the rooted diamond.

\paragraph{Transversal structures \cite{Fus09}.} A triangulation of a 4-gon $(S,W,N,E)$ with no separating triangle carries a transversal structure if its interior edges are coloured red or blue and oriented, so that the following hold:
\begin{itemize}[leftmargin=*]
\item[(T1)] at the four outer vertices, every interior edge points out of $S$, into $N$, out of $W$ and into $E$, red at $S$ and $N$, blue at $W$ and $E$;
\item[(T2)] around each interior vertex, the edges form four non-empty groups in clockwise order: outgoing red, outgoing blue, incoming red, incoming blue.
\end{itemize}

The similarity of the two sets of local rules is noted in \cite[pp.~14 and 34]{Nar22}. On the diamond they correspond exactly, as follows.

\begin{proposition}[dictionary]\label{prop:dict}
Let $k\ge1$. Colour timelike edges red and spacelike edges blue, and keep the future orientation on red edges. Each spacelike edge then carries exactly one orientation making (T1)--(T2) hold. This gives a bijection between LCDT configurations of the diamond with $k$ inner vertices and triangulated transversal structures of the 4-gon with $k$ inner vertices (Figure~\ref{fig:example}(a,b)). Under it, stt triangles are those with two red edges, and sst triangles are those with two blue edges.
\end{proposition}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_example.pdf}
\caption{(a) One of the $\figexNconf$ LCDT configurations of the diamond with $k=\figexK$ inner vertices: timelike edges solid, oriented to the future; spacelike edges dashed. (b) The same configuration as a transversal structure $T$ (Proposition~\ref{prop:dict}): timelike edges red, spacelike edges blue, oriented by the rule of the proof. Its timelike skeleton has $F=\figexF$ faces. (c) Its quarter-turn $T^*$ (Proposition~\ref{thm:duality}), drawn rotated by a quarter-turn so that the new $S$ is at the bottom: inner edges change colour and the former red ones are reversed. It has $F(T^*)=\figexFstar=k+3-F(T)$. The configuration is taken from the exhaustive enumeration, and the script that draws it checks (T1)--(T2) for $T$ and $T^*$.}
\label{fig:example}
\end{figure}

For $k=0$ the 4-gon has two transversal structures, the blue chord $WE$ and the red chord $SN$, but only the first is an LCDT configuration: with the boundary timelike, the red chord would create two triangles with three timelike edges.

\begin{proof}
\emph{Triangles.} In an stt triangle both timelike edges are incoming or both outgoing at the apex. Indeed, the two timelike edges are consecutive around the apex, and two consecutive timelike edges lie in the same group there: at an interior vertex the future and past groups are separated by spacelike groups, and $S$ and $N$ have only one group. The apex is not $W$ or $E$: the only timelike edges at $W$ are $WS$ and $WN$, so the triangle would be $SWN$ (or $SEN$), whose third side $SN$ is timelike because every edge at $S$ is, and the triangle would be ttt. (Physically, a chain $u\to v\to w$ would make $u,w$ timelike-related, so $uw$ could not be spacelike.)

\emph{Orientation of spacelike edges.} At a vertex $u$, call a spacelike edge \emph{outgoing} if it lies in the spacelike group that follows the future timelike group in clockwise order, and \emph{incoming} if it lies in the other spacelike group. With the drawing above, every interior edge is outgoing at $W$ and incoming at $E$. By Lemma~\ref{lem:defect} below, every spacelike edge is outgoing at one end and incoming at the other. Orient it accordingly. No other orientation works: with the red orientation fixed, (T2) at an interior end makes a blue edge outgoing exactly when it lies clockwise between the red-out and the red-in group, and (T1) fixes the blue edges at $W$ and $E$; every spacelike edge has an end of one of these kinds. Once the result is known to be a transversal structure, this uniqueness also follows from \cite[Prop.~2]{Fus09}, by which the orientations of a transversal structure are determined by its colours. The clockwise order at every interior vertex is then exactly (T2), and (T1) holds at the outer vertices.

\emph{Converse.} For $k\ge1$, every inner face of a transversal structure is a triangle with both colours \cite[Lemma~2.6]{FNS24}, \cite{Fus09}. With the boundary coloured red, this also holds for the four triangles at the boundary edges, since there is no chord $SN$ or $WE$: for $k\ge1$ such a chord would make one of the two triangles it cuts off a separating triangle, which Lemma~\ref{lem:irred} excludes. By Lemma~\ref{lem:faces} below, a triangle with two red sides is the bottom or top cap of a red face, so its two timelike edges both leave or both enter the apex. Forgetting the blue orientation therefore gives a configuration obeying the Loll--Ruijl rules.

\emph{Boundary and irreducibility.} The boundary rule of the diamond is (T1). The definition of \cite{Fus09} also requires the triangulation to have no separating triangle; Lemma~\ref{lem:irred} shows that this holds automatically.
\end{proof}

\begin{lemma}\label{lem:irred}
Colour and orient the inner edges of a triangulation of the 4-gon so that (T1) and (T2) hold, the boundary edges being red and oriented $S\to W\to N$ and $S\to E\to N$. Then the orientation has no directed circuit, and the triangulation has no separating triangle. In particular every LCDT configuration of the diamond is an irreducible triangulation in the sense of \cite{Fus09}, and it has no closed timelike curve.
\end{lemma}

This is known: a triangulation of the 4-gon carries a transversal structure if and only if it has no separating triangle \cite[Prop.~9]{Nar22}, recalling \cite[Prop.~1.12]{Fus07}, the existence part being credited to \cite{He93} in \cite[Remark~2]{FNS24}; for the equivalent regular edge labelings and rectangular duals, see \cite{KK85,He93,KH97}. For a transversal structure, the red edges together with the four outer edges form an acyclic orientation \cite[Lemma~2.6]{FNS24}. For LCDT, \cite[\S5]{LR15} note that local vertex causality does not exclude their closed timelike curves, which wind around the spatial direction of the torus, ``although it does prevent the occurrence of contractible timelike loops'', citing \cite{Hoe12}; on the diamond every closed curve is contractible, so the last assertion of the lemma is the diamond analogue of that statement, with the boundary rule (T1) at the outer vertices. We include a short proof for completeness; it uses only the local rules (T1)--(T2) and the boundary of the diamond.

\begin{proof}
\emph{Acyclicity.} The orientation of all edges has no directed circuit. We follow the argument of \cite[Prop.~1]{Fus09}, which is stated there for irreducible triangulations but uses only the local rules. A circuit enclosing the fewest faces is not a face, since every inner face has a vertex at which both its sides are outgoing or both incoming. Indeed, two of its sides have the same colour and are consecutive at their common vertex $x$. If $x$ is inner, they lie in one group by (T2). If $x$ is $S$ or $N$, all edges at $x$, boundary edges included, leave $S$ or enter $N$. If $x$ is $W$ or $E$, either both are inner edges, which all leave $W$ or all enter $E$ by (T1), or they are the two boundary edges at $x$; these bound a face only when $SN$ is a chord, and that face, $SWN$ or $SEN$, has both its sides at $S$ outgoing. Since the circuit $C$ is not a face, it encloses at least two faces, so the face inside $C$ along one of its edges has a side $e$ that is not on $C$ (otherwise $C$ would be the boundary of that face); $e$ is incident to a vertex $v$ of $C$. A directed circuit that lies in the closed disk bounded by $C$ and differs from $C$ encloses fewer faces than $C$. If $e$ leaves $v$, follow out-edges from $e$. Edges do not cross $C$, so the path stays in the closed disk bounded by $C$, and since the outer vertices lie on the boundary of the disk, every vertex strictly inside $C$ is inner and has out-edges by (T2). The path therefore continues until it meets $C$ again, at a vertex $w$, and it cannot revisit a vertex strictly inside $C$ first, since that would close a directed circuit through a vertex strictly inside $C$. If $w=v$, the path itself is such a circuit; otherwise the path from $v$ to $w$, which contains $e$, and the arc of $C$ from $w$ to $v$ form one. Either way there is a directed circuit enclosing fewer faces than $C$, a contradiction. If $e$ enters $v$, do the same with in-edges followed backwards, and close the path with the arc of $C$ from $v$ to $w$.

\emph{Four paths.} From an inner vertex $u$, follow red out-edges, blue out-edges, red in-edges backwards, or blue in-edges backwards. By acyclicity each of these four paths is finite, so it ends at an outer vertex.

\emph{The paths meet only at $u$.} If an out-path and an in-path from $u$ shared a vertex $x\neq u$, they would close a directed circuit. Now let the red and blue out-paths first meet again at $x$. No outer vertex lies on both a red and a blue out-path from $u$: such a path enters its first outer vertex through an inner edge, so by (T1) a red out-path first reaches the outer vertices at $N$ and a blue one at $E$, and neither can continue from there; so $x$ is an inner vertex. The two segments from $u$ to $x$ bound a disc $R$. By planarity, either the angle of $R$ at $u$ contains the two in-groups of $u$, or the angle of $R$ at $u$ runs clockwise from the red-out to the blue-out group, and then the angle of $R$ at $x$ runs clockwise from the incoming blue edge to the incoming red edge, so it contains the two out-groups of $x$. Either way an edge enters $u$ from $R$ or leaves $x$ into $R$. Continued inside $R$, it gives a directed path that reaches the boundary of $R$ and closes a circuit, which is impossible. The two in-paths are treated in the same way with all orientations reversed.

\emph{Conclusion.} If a triangle $C$ had a vertex $u$ strictly inside, the four paths from $u$ end at outer vertices, which are not inside $C$, so they leave the inside of $C$ through four distinct vertices of $C$. A triangle has only three.
\end{proof}

\begin{lemma}\label{lem:defect}
In an LCDT configuration of the diamond, every spacelike edge is outgoing at exactly one of its two ends.
\end{lemma}

\begin{proof}
Call a spacelike edge \emph{defective} if it is outgoing at both ends or incoming at both ends. The two triangles at an edge do not exclude this by themselves; the argument is global.

\emph{Local step.} Let $uv$ be defective, say outgoing at both ends, and let $uvw$ be a triangle at $uv$, with $u,v,w$ in counter-clockwise order. Clockwise around $u$ the edge $uw$ comes just before $uv$; around $v$ the edge $vw$ comes just after $vu$; around $w$ the edge $wv$ comes just before $wu$. If $uvw$ is stt with both timelike edges entering $w$, then $uv$ follows the future group at $u$ and precedes it at $v$, so it is outgoing at $u$ and incoming at $v$; if both leave $w$, the reverse holds. Either way $uv$ is not defective, so $uvw$ is sst. If its timelike edge is $uw$, then $uv$ outgoing at $u$ forces $u\to w$; at $w$ the edge $wu$ is then past and comes just after $wv$, so $wv$ is outgoing at $w$; at $v$, $vw$ lies in the same spacelike group as $vu$, so it is outgoing at $v$ as well. If the timelike edge is $vw$, then $vu$ outgoing at $v$ forces $vw$ to be past at $v$, i.e.\ $w\to v$; at $w$ the edge $wv$ is then future and comes just before $wu$, so $wu$ is outgoing at $w$, and it is outgoing at $u$ because it lies in the same group as $uv$. In both cases the other spacelike edge of $uvw$ is defective of the same kind. The incoming case follows by reversing time. Here $u$ and $v$ are not $S$ or $N$, whose edges are all timelike, and $w$ can be $S$ or $N$ only when $uvw$ is stt, a case that uses no fact at $w$. If $u$, $v$ or $w$ is $W$ or $E$, the same argument applies: $w$ cannot be $W$ or $E$, since $uvw$ would be sss; $W$ can only be an end of an outgoing defective edge, and $E$ only of an incoming one; and, clockwise through the interior, the interior edges at $W$ form one spacelike group from the future edge $WN$ to the past edge $WS$, and those at $E$ one group from the past edge $ES$ to the future edge $EN$.

\emph{Chains.} Hence both triangles at a defective edge are sst, and each contains a second defective edge. Boundary edges are timelike, so the triangles that contain defective edges form disjoint cyclic chains. Joining, inside each such triangle, the midpoints of its two defective edges gives disjoint simple closed curves in the open disk. Each crosses the defective edges of its chain once and no other edge.

\emph{Counting.} Let $\Gamma$ be one of these curves. Let $n$ be the number of vertices inside $\Gamma$. Since $\Gamma$ and its inside lie in the open disk, these are interior vertices of the diamond. Each chain edge meets $\Gamma$ once, transversally, so its ends lie on opposite sides, and $n\ge1$. A triangle not in the chain is disjoint from $\Gamma$, so its vertices lie on one side. Hence the edges joining the two sides are exactly the chain edges, and the triangles with vertices on both sides are exactly the chain triangles. Let $T_{\rm in}$ be the number of triangles with all three vertices inside $\Gamma$, and let $R_t$ (resp.\ $R_s$) be the number of crossed triangles whose timelike edge (resp.\ whose vertex common to the two crossed edges) lies inside. Call a corner of a triangle \emph{changing} if its two edges are of different kinds at that vertex, among future timelike, past timelike and spacelike. Every stt or sst triangle has exactly two changing corners, and every interior vertex has exactly four, one between each pair of consecutive groups. Counting the changing corners at the vertices inside $\Gamma$ gives $4n=2T_{\rm in}+2R_t$: a triangle inside $\Gamma$ has both its changing corners inside, and a crossed triangle is sst, so its two changing corners are the ends of its timelike edge, which are inside for the $R_t$ triangles and outside for the $R_s$ triangles. Now collapse the outside of $\Gamma$ to one point. This gives a cell decomposition of the sphere with $n+1$ vertices, $E_{\rm in}+R_t+R_s$ edges, where $E_{\rm in}$ counts the edges with both ends inside, and $T_{\rm in}+R_t$ triangles and $R_s$ digons as faces. Counting sides of faces gives $2E_{\rm in}=3T_{\rm in}+R_t$, and Euler's formula then gives $T_{\rm in}+R_t=2n-2$. So $4n=4n-4$, a contradiction. Hence no edge is defective.
\end{proof}

The exhaustive enumeration below confirms that no defective edge occurs for $k\le6$. For the colour-only version of transversal structures, \cite[\S3]{Fus09} likewise notes that the propagation of orientations ``is not straightforward''.

\paragraph{Counting check.} Counted by $k$ inner vertices, both sides give $1,2,6,24,116,642,3938$ for $k=1,\dots,7$, and the LCDT count is $1$ at $k=0$. These are the numbers $t_k(0)$ of \cite[\S3]{FNS24} and the numbers of generic rectangulations with $k$ rectangles \cite{Rea12} (OEIS A342141), in line with the classical bijection between transversal structures and rectangular duals \cite{KH97,Fus09}. We checked this with two independent programs: plane permutations with weighted faces, and the walk count of \S\ref{sec:walk}.

\paragraph{Exhaustive check of Proposition~\ref{prop:dict} and Lemma~\ref{lem:irred}.} For $k\le6$ we generated all simplicial triangulations of the 4-gon with $k$ inner vertices ($2,5,20,100,570,3542,23\,400$, in agreement with Brown's formula \cite{Bro64}), and on each of them all labellings allowed by the Loll--Ruijl rules taken literally (triangle types, no timelike chain in an stt triangle, four non-empty cyclic groups at inner vertices, diamond boundary). We found $1,1,2,6,24,116,642$ configurations. Each of them is mapped by the orientation rule of the proof to a transversal structure (no spacelike edge is defective, and (T1)--(T2) hold), and none lies on a triangulation with a separating triangle, although such triangulations are the large majority ($22\,992$ of $23\,400$ at $k=6$).

\paragraph{The timelike skeleton.} The red edges form a plane bipolar orientation from $S$ to $N$ with no transitive edge, a plane bipolar poset \cite[Lemma~2.6]{FNS24}. A red face has $i+1\ge2$ edges on its left and $j+1\ge2$ on its right. It is filled by a ``ladder'' of blue edges, and there are exactly $\binom{i+j-2}{i-1}$ ways to place it \cite[Lemma~2.7 and Thm~3.1, $v=0$]{FNS24}.

\section{The LCDT action is a weight per timelike face}\label{sec:weight}

\begin{lemma}\label{lem:faces}
A red face of type $(i,j)$ contains exactly two stt triangles, the caps at its bottom and top vertices, and $i+j-2$ sst triangles, one between each pair of consecutive rungs of its ladder.
\end{lemma}

\begin{proof}
Write the left side of the face as $\mathrm{bot}=L_0,L_1,\dots,L_i,\mathrm{top}$ and the right side as $\mathrm{bot}=R_0,R_1,\dots,R_j,\mathrm{top}$. The ladder is a lattice path from the rung $L_1R_1$ to the rung $L_iR_j$ with $i-1$ left moves and $j-1$ right moves. The face is cut into the bottom cap $(\mathrm{bot},L_1,R_1)$, with red sides $\mathrm{bot}L_1$ and $\mathrm{bot}R_1$; one triangle $(L_l,L_{l+1},R_r)$ or $(L_l,R_r,R_{r+1})$ per step of the path, each with one red side; and the top cap $(L_i,R_j,\mathrm{top})$. The two caps have two red sides each; every other triangle has two blue sides.
\end{proof}

Lemma~\ref{lem:faces} is the timelike counterpart, under the exchange of t and s, of the description of the ``bubbles'' of \cite[\S\S3 and~6.4]{LR15}, who refer to \cite{Hoe12,JL13a,JL13b} for their definition and discussion: a bubble is a contractible loop of spacelike links decorated inside by timelike links only, and it ``always has two sst-triangles at its end points and consists of stt-triangles otherwise''.

Let $F$ be the number of faces of the red skeleton, $k$ the number of inner vertices and $V=k+4$. By Euler's formula a triangulated 4-gon has $N_2=2V-6=2k+2$ triangles; on the diamond this replaces the incidence relations \cite[eq.~(5)]{LR15}, which are stated for the torus and give $N_2=2N_0$ there. Since every triangle is stt or sst, $\Nstt+\Nsst=N_2$, so at fixed $N_2$ the action depends on a configuration only through $\Nstt$; Lemma~\ref{lem:faces} identifies $\Nstt=2F$, so that $\Nsst=2k+2-2F$. Hence the Loll--Ruijl weight of a configuration with $k$ inner vertices is
\begin{equation}\label{eq:mu}
e^{-\lambda a^2(c_1\Nstt+c_2\Nsst)}=e^{-2\lambda a^2c_2(k+1)}\,\mu^F,\qquad \mu=e^{-2\lambda a^2(c_1-c_2)}.
\end{equation}

\begin{proposition}\label{prop:weight}
At fixed number $k\ge1$ of inner vertices (equivalently, of triangles), LCDT$(\alpha,\lambda)$ on the diamond is the law on triangulated transversal structures with weight $\mu^F$, where $F$ is the number of red faces.
\end{proposition}

When $\alpha\neq1$ the physical area $a^2(c_1\Nstt+c_2\Nsst)$ is not fixed by $k$, so the fixed-$k$ measure still depends on $\lambda$, through $\mu$. In what follows LCDT($\alpha$) means the model at the critical coupling $\lambda_c(\alpha)$ of \S\ref{sec:walk}, a prescription discussed there.

\begin{itemize}[leftmargin=*]
\item $c_1^2-c_2^2=(\alpha^2-1)/16$, so for $\lambda>0$ we have $\mu>1$ for $\alpha<1$, $\mu=1$ exactly at $\alpha=1$, and $\mu<1$ for $\alpha>1$.
\item At $\alpha=1$ the model is the uniform measure on transversal structures. This is the isotropic point simulated, on the torus, in \cite{LR15}.
\item Equivalently, the red skeleton is a plane bipolar orientation in which a face of type $(i,j)$, $i,j\ge1$, has weight $w(i,j)=\mu\binom{i+j-2}{i-1}$. Faces with $i=0$ or $j=0$ have weight $0$.
\end{itemize}
The weight depends on the left and right lengths of a face separately, not only on its degree. This is why the KMSW theorem for degree-only weights \cite[Thm~6]{KMSW19}, which always gives $\rho=-1/2$, does not cover LCDT at any $\alpha$.

\section{Exact space--time duality}\label{sec:duality}

\begin{proposition}\label{thm:duality}
Let $1/4<\alpha<4$, $\lambda>0$, and consider diamonds with a fixed number $k\ge1$ of inner vertices. The LCDT measure at $(1/\alpha,\alpha\lambda)$ is the image of the LCDT measure at $(\alpha,\lambda)$ under the exchange of space and time. On the diamond, this exchange is the quarter-turn of transversal structures (red $\leftrightarrow$ blue, outer labels rotated). Equivalently $\mu\leftrightarrow1/\mu$, and the face polynomials satisfy
\begin{equation}\label{eq:palin}
P_k(\mu):=\sum_{T:\,k\text{ inner vertices}}\mu^{F(T)}=\mu^{k+3}\,P_k(1/\mu).
\end{equation}
\end{proposition}

\begin{proof}
\emph{The coefficients.} From the definitions, $c_2(1/\alpha)=c_1(\alpha)/\alpha$ and $c_1(1/\alpha)=c_2(\alpha)/\alpha$. So $\alpha\lambda\,(c_1(1/\alpha)\Nstt+c_2(1/\alpha)\Nsst)=\lambda\,(c_2(\alpha)\Nstt+c_1(\alpha)\Nsst)$: the roles of stt and sst are swapped.

\emph{Rotated structure.} Let $T^*$ be the quarter-turn of $T$. Interior edges change colour, and the four boundary edges stay timelike under the diamond convention. The four triangles on the boundary have one interior edge of each colour, so they are stt in both $T$ and $T^*$. Every other triangle changes type. Hence $\Nstt(T)+\Nstt(T^*)=(2k+2-4)+8$, that is, $F(T)+F(T^*)=k+3$. This needs the four boundary triangles to be distinct. Two of them coincide only if the chord $WE$ or $SN$ is present; $SN$ would close a ttt triangle, and for $k\ge1$ the chord $WE$ would make $WNE$ or $SWE$ a separating triangle, which Lemma~\ref{lem:irred} excludes.

\emph{Conclusion.} Explicitly (Figure~\ref{fig:example}(c)), $T^*$ is obtained by swapping the colours of the inner edges, reversing the inner edges that become blue, and relabelling the outer vertices so that the former $W,N,E,S$ become the new $S,W,N,E$; the boundary edges are re-oriented by the diamond convention for the new labels (this reverses the old $SW$ and $EN$; boundary orientations do not enter (T1)--(T2)). One checks that (T1) and (T2) are preserved (the clockwise order red-out, blue-out, red-in, blue-in at an inner vertex is mapped to itself), and four quarter-turns give back $T$, so this is a bijection on transversal structures of the 4-gon with $k$ inner vertices. (We also checked by computer, on 620 sampled structures with $k$ from 6 to 3000, that $T^*$ satisfies (T1)--(T2), that $F(T)+F(T^*)=k+3$, and that the opposite relabelling, with the same reversal rule, fails.) This gives the polynomial identity. The Boltzmann weights satisfy $w_{(1/\alpha,\alpha\lambda)}(T^*)=w_{(\alpha,\lambda)}(T)\,e^{-4\lambda a^2(c_2-c_1)}$, with a factor that does not depend on $T$ or on $k$, so the normalised measures coincide at fixed $k$. Summed over $k\ge1$, the two grand-canonical sums differ term by term by the same factor, so one converges if and only if the other does, and then the normalised measures coincide as well. These sums converge above the critical coupling $\lambda_c(\alpha)$ of \S\ref{sec:walk} and diverge below it: by \eqref{eq:mu} and \S\ref{sec:walk}, the $k$-th term is $g(\lambda)^k$ up to a factor subexponential in $k$, with $g(\lambda)=e^{-2\lambda a^2c_2}G(\mu)$, which equals $1$ at $\lambda_c$ and is strictly decreasing in $\lambda$, since every Boltzmann weight $e^{-\lambda a^2(c_1\Nstt+c_2\Nsst)}$ is, with $c_1\Nstt+c_2\Nsst\ge\min(c_1,c_2)(2k+2)$. For instance at $\alpha=1$, where $\lambda_ca^2=2\ln(27/2)/\sqrt3\approx3.01$, the terms at $\lambda a^2=1$ grow like $\big(\tfrac{27}{2}e^{-\sqrt3/2}\big)^k\approx5.68^k$, up to a power of $k$ \cite[Thm~4.3]{FNS24}, and the sums diverge.
\end{proof}

\begin{remark}
For $k=0$ the only configuration is the blue diagonal $WE$, so $P_0=\mu$; its quarter-turn, the red diagonal $SN$, would create ttt triangles and is not a configuration. This boundary case does not affect the measures at large $k$.
\end{remark}

\paragraph{Exact check.} By Euler's formula for the red skeleton, $F$ equals the number of inner red edges minus $k-1$, so \eqref{eq:palin} is equivalent to the red/blue symmetry of the count of transversal structures by inner vertices and red edges. This symmetry is manifest in the definition of transversal structures, through the quarter-turn, but not in the walk encoding of \cite{FNS24}, which they obtain by breaking ``the symmetry of the roles played by red edges and blue edges'' \cite[\S2.4]{FNS24}. The content of Proposition~\ref{thm:duality} is the identification of the parameters. We enumerated all structures for $k\le8$, and computed $P_k$ exactly for $k\le80$ with an integer version of the recursion of Appendix~\ref{app:sampler}. For $1\le k\le80$ the face polynomials are palindromic around $(k+3)/2$; for example
\[
P_8=\mu^2\,(1+247\mu+3162\mu^2+9687\mu^3+9687\mu^4+3162\mu^5+247\mu^6+\mu^7).
\]

\paragraph{On the walk side.} With the tilt $s$ of \S\ref{sec:walk}, the duality acts as the involution $s\mapsto(1-2s)/(2-3s)$, which fixes $s=1/3$. One checks directly that $\mu(s')=1/\mu(s)$, $G(s')=G(s)/\mu(s)$, and that $\rho(s')=\rho(s)$. The red-skeleton walks of LCDT($\alpha$) and LCDT($1/\alpha$) therefore have the same correlation. Since the red skeleton of $T^*$ is the blue skeleton of $T$, a different planar map, this is a consistency check rather than a logical necessity: it is what one expects if both skeletons converge jointly to the same LQG surface, as is proved for a bipolar-oriented triangulation and its dual \cite{GHS16}. Numerically, $\rho(\mu=20)=\rho(\mu=1/20)=-0.93629789$.

\paragraph{Prior work.} \cite[\S3]{LR15} note that swapping the labels t and s maps admissible triangulations to admissible ones, and that the Boltzmann weights differ when $\alpha\neq1$. \cite{Jia21} shows that $g\mapsto-g$ is a global symmetry of Lorentzian 2D gravity and remarks that it explains the $\alpha=1$ case of LCDT. In Lorentzian signature, $g\mapsto-g$ turns spacelike edges of squared length $a^2$ into timelike ones and timelike edges of squared length $-\alpha a^2$ into spacelike ones, at fixed areas. It therefore maps $(\alpha,a^2)$ to $(1/\alpha,\alpha a^2)$, which at fixed lattice unit is $(\alpha,\lambda)\mapsto(1/\alpha,\alpha\lambda)$. Proposition~\ref{thm:duality} is the Euclidean counterpart of this symmetry, after Wick rotation, at every $\alpha$. \cite{Jia21} also stresses that with boundaries the two partner configurations are in general physically inequivalent (spacelike versus timelike boundaries). On the diamond the boundary is timelike on both sides, by convention, and the quarter-turn maps diamonds to diamonds for $k\ge1$ after relabelling the outer vertices. What is added here is the explicit Euclidean statement on the diamond, its form as the quarter-turn of transversal structures, and its action on the walk.

\section{Walk encoding, criticality and \texorpdfstring{$\gamma(\alpha)$}{gamma(alpha)}}\label{sec:walk}

\paragraph{Encoding.} The KMSW bijection \cite{KMSW19}, as specialised to transversal structures in \cite[Prop.~2.8, Lemma~2.7 and Thm~3.1]{FNS24}, encodes a plane bipolar orientation of the diamond by a lattice walk in the quadrant from $(0,1)$ to $(1,0)$. An edge-step is $\mathrm{SE}=(1,-1)$ and a face of type $(i,j)$ is a step $(-i,j)$. For the red skeleton, $i,j\ge1$, and the ladder in each face is an independent uniform choice among $\binom{i+j-2}{i-1}$. With $m=k+2$ SE steps, a structure with $F$ faces has weight $\mu^F\prod\binom{i+j-2}{i-1}$.

\paragraph{I.i.d.\ representation.} Fix $s\in(0,1/2)$ and let the steps be i.i.d.\ with
\begin{equation}\label{eq:law}
\mathbb P(\mathrm{SE})=u=\frac{\mu s^2(1-s)}{(1-2s)^2},\qquad \mathbb P\big((-i,j)\big)=\mu\binom{i+j-2}{i-1}s^{i+j}.
\end{equation}
This is a probability law exactly when $\mu s^2(2-3s)=(1-2s)^2$, and it then has zero drift; this is the exponential tilting of \cite[\S4]{FNS24} (see also \cite{BRS14}). Along any walk from $(0,1)$ to $(1,0)$ with $m$ SE steps, $\sum(i+j)=2(m-1)$ is fixed. Therefore the i.i.d.\ walk, stopped at its $m$-th SE step and conditioned to stay in the quadrant and to end at $(1,0)$, is exactly the fixed-$k$ model with weight $\mu^F$, $\mu=\mu(s)$ and $k=m-2$ inner vertices; at $s=s(\alpha)$ below, it is LCDT($\alpha$). Steps have exponential tails, with ratio $2s<1$.

\paragraph{Exact parametric forms.} As functions of $s$:
\begin{equation}\label{eq:closed}
\mu(s)=\frac{(1-2s)^2}{s^2(2-3s)},\qquad G(s)=\frac{2-3s}{s^2(1-s)},\qquad 1+\rho(s)=\frac{s(1-2s)}{2(1-s)^2},\qquad \rho=-\cos\!\Big(\frac{\pi\gamma^2}{4}\Big).
\end{equation}
\begin{itemize}[leftmargin=*]
\item Here $G=1/(us^2)$ is the exponential growth rate per vertex: $P_k(\mu)\sim C(\mu)\,G^k\,k^{-1-\pi/\theta}$ with $\theta=\arccos(-\rho)$, by the local limit theorem for walks in cones \cite[Thm~6]{DeW15}, with the assumption that the start and end points lie in $K_+$ and $\tilde K_+$, which \cite[Remark~5]{DW15} adds to its statement, applied to the epoch walk of \S\ref{sec:limits}, whose hypotheses, these included, are checked there.
\item $\mu(s)$ decreases strictly from $\infty$ to $0$ on $(0,1/2)$, since $\frac{d}{ds}\ln\mu=-\frac{4}{1-2s}-\frac{2}{s}+\frac{3}{2-3s}$ and $\frac{3}{2-3s}<\frac{4}{1-2s}$ there. Each $\mu>0$ therefore has a unique $s(\mu)$, and we write $\rho(\mu)$, $\gamma(\mu)$ for the values at $s(\mu)$.
\item $\rho$ was checked against the exact step law to 10 digits for $\mu=1$, $20$, $1/20$ and $100$.
\item $\mu=1$ gives $s=1/3$, $\rho=-7/8$, $G=27/2$ and $\gamma^2=(4/\pi)\arccos(7/8)\approx0.6434$. The values of $G$ and $\rho$ are those of \cite[Thm~4.3]{FNS24} at $v=0$. This is the maximum of $\rho$, hence of $\gamma$, over $s\in(0,1/2)$.
\item $\rho\to-1$, so $\gamma\to0$, as $\mu\to0$ or $\mu\to\infty$.
\end{itemize}

\paragraph{Criticality.} Summing over volumes, the grand-canonical weight is $e^{-2\lambda a^2c_2V}G(\mu)^V$ up to polynomial factors, so the sums converge above the coupling $\lambda_c$ with $e^{2\lambda_ca^2c_2}=G(\mu)$ and diverge below it. As in DT and CDT, we take the continuum limit with the bare coupling tuned to $\lambda_c$. Combined with $\ln\mu=-2\lambda a^2(c_1-c_2)$, the critical line is
\begin{equation}\label{eq:crit}
\mu=G(\mu)^{1-r},\qquad r=\frac{c_1}{c_2}=\sqrt{\frac{4\alpha-1}{\alpha(4-\alpha)}}.
\end{equation}
This has a unique solution $s(\alpha)$ for each $\alpha\in(1/4,4)$, and $s(\alpha)$ is increasing with $s(1)=1/3$, i.e.\ $\mu=1$ exactly at $\alpha=1$. Indeed the equation reads $r(\alpha)=R(s)$, with $R(s)=\ln(G/\mu)/\ln G$. On $(0,1/2)$, $G$ decreases to $4$, and $G/\mu=(2-3s)^2/((1-s)(1-2s)^2)$ increases from $4$, since $\frac{d}{ds}\ln(G/\mu)=\frac{1}{1-s}+\frac{2}{(1-2s)(2-3s)}>0$. So $R$ increases strictly from $0$ ($s\to0$) to $\infty$ ($s\to1/2$), while $r$ increases strictly from $0$ to $\infty$ on $(1/4,4)$. As $\rho(s)$ is maximal at $s=1/3$, $\gamma(\alpha)$ increases on $(1/4,1]$ and decreases on $[1,4)$. The two ends behave as follows.
\begin{itemize}[leftmargin=*]
\item As $\alpha\to1/4$, $r\to0$ forces $s\to0$, so $\mu\to\infty$. At fixed $k\ge1$ the measure concentrates on the configurations with $F$ maximal. The $F$ faces satisfy $\sum(i+j)=2(k+1)$ and $i+j\ge2$, so $F\le k+1$, with equality only if every red face is of type $(1,1)$. The walk then alternates between $(0,1)$ and $(1,0)$, so the maximiser is unique. It has no sst triangle, so every inner vertex has exactly two spacelike edges, as in CDT. On the diamond it is a single spacelike slice $W v_1\cdots v_k E$, each $v_l$ joined to $S$ and $N$. CDT with several slices does not fit in the diamond: two consecutive interior edges at $W$ would bound an sst triangle.
\item As $\alpha\to4$, $r\to\infty$ and $\mu\to0$. This is the dual statement, with a single timelike path from $S$ to $N$.
\end{itemize}
In both limits $\gamma\to0$ and $c\to-\infty$. For their $v$-weighted family, $c(v)\to-\infty$ as $v\to\infty$, and \cite{FNS24}, after their Cor.~4.4, find this ``consistent with the assumption that a random $v$-weighted transversal structure should approach the behaviour of a regular lattice as $v$ gets large'', citing \cite{DG20} for the Hausdorff dimension; by the bounds of \cite[Thm~1.2]{DG20}, $\dg\to2$ as $\gamma\to0$. Whether the large-$k$ geometry near the endpoints approaches two-dimensional CDT, whose Hausdorff dimension is 2 \cite{AL98}, \cite[Thm~3]{DJW10}, is not addressed here. On the diamond the question cannot even be posed for CDT with many slices; it needs other boundary conditions (\S\ref{sec:disc}).

\paragraph{The critical coupling is a prescription.} Tuning $\lambda$ to $\lambda_c$ is what makes $\mu$, hence $\gamma$, a function of $\alpha$: at fixed $k$ every $\lambda>0$ defines a model, and $\lambda a^2\to0$ at fixed $\lambda$ would instead give $\mu\to1$, hence $\gamma=\gamma(\mu{=}1)$, for every $\alpha$. The ensemble at fixed physical area, in which $\lambda$ plays no role, leads to \eqref{eq:crit} at the level of a saddle point. Assume that the number of configurations with $k$ inner vertices and $F$ red faces is $e^{k\phi(F/k)+o(k)}$ with $\phi$ concave, so that $\ln G(\mu)=\max_f[\phi(f)+f\ln\mu]$. Maximising $k\phi(F/k)$ at fixed area $2c_2(k+1)+2(c_1-c_2)F$, with a Lagrange multiplier $\eta$, gives $-\ln\mu^*=2\eta(c_1-c_2)$ and $\ln G(\mu^*)=2\eta c_2$, where $\mu^*$ is the fugacity conjugate to the maximiser. This is \eqref{eq:crit}, with $\eta=\lambda_ca^2$. We do not prove the equivalence of the two ensembles. With the exact counts for $k\le80$, the mean of $F/k$ over configurations in a window of fixed physical area agrees with its exact fixed-$k$ value at $\mu(\alpha)$ to within $0.008$, for seven values of $\alpha$ from $0.3$ to $1/0.3$, while its value at $\mu=1$ is off by up to $0.26$.

\paragraph{The protocols of \cite{LR15}.} Loll and Ruijl keep the volume $V_2$ in a narrow window around a target value by a quadratic term in the action, ``tune the cosmological constant $\lambda$ such that the measured volumes are distributed symmetrically around'' that value, and ``only collect data from triangulations that have precisely this target volume'' \cite[\S4]{LR15}. At their $\alpha=1$, $V_2$ is proportional to the number $N_2$ of triangles \cite[\S4, footnote~2]{LR15}; on the diamond, fixing $N_2=2k+2$ is fixing $k$. For their CDT check they set $\alpha=1/4$ ``while maintaining the constraint $N_2\equiv N_{sst}+N_{stt}=\text{constant}$'', observe that ``the triangulations quickly become pure CDT configurations'', and in addition disable sst triangles completely \cite[\S4]{LR15}. On the diamond, extending \eqref{eq:LR} to $\alpha=1/4$ as they do, $c_1=0$, so at fixed $k$ the weight is $\mu^F$ with $\mu=e^{2\lambda a^2c_2}$, finite for finite $\lambda$: Propositions~\ref{prop:A} and~\ref{prop:B} apply, with $\gamma(\mu)>0$. At fixed finite $\mu$, the mean of $F/k$ tends to $d\ln G/d\ln\mu=(1-2s)/(1-s)$ as $k\to\infty$, since $P_k^{1/k}\to G$ and $\ln P_k$ is convex in $\ln\mu$, so a fraction $s/(1-s)>0$ of the triangles remains sst on average. On the diamond it is therefore the removal of sst triangles, not the choice $\alpha=1/4$ at finite $\lambda$, that leaves the single configuration of the CDT end. On the critical line, by contrast, $e^{2\lambda_ca^2c_2}=G(\mu)$ and \eqref{eq:crit} give $\ln(G/\mu)=2\lambda_ca^2c_1$; as $\alpha\to1/4$, $G/\mu\to4$ and $c_1\to0$, so $\lambda_ca^2\to\infty$. For $\alpha\neq1$, fixing $N_2$ and fixing the physical area define different ensembles; the critical line corresponds to the second, at the level of the saddle point above.

\begin{table}[ht]
\centering
\begin{tabular}{cccccccc}
\toprule
$\alpha$ & $\mu$ & $\rho$ & $\gamma^2$ & $c$ & $d$ (Ding--Gwynne) & $d$ (Watabiki)\\
\midrule
0.26 & 317 & $-0.981$ & 0.248 & $-84.3$ & 2.33 & 2.23\\
0.30 & 11.4 & $-0.922$ & 0.507 & $-35.1$ & 2.54 & 2.46\\
0.50 & 2.08 & $-0.881$ & 0.628 & $-26.2$ & 2.64 & 2.56\\
1 & 1 & $-0.875$ & 0.643 & $-25.3$ & 2.65 & 2.57\\
2 & 0.48 & $-0.881$ & 0.628 & $-26.2$ & 2.64 & 2.56\\
3.5 & 0.053 & $-0.935$ & 0.462 & $-39.6$ & 2.51 & 2.42\\
\bottomrule
\end{tabular}
\caption{The critical line. The central charge is $c=25-6(2/\gamma+\gamma/2)^2$. The last two columns are the Ding--Gwynne guess and Watabiki's prediction for $\dg$ (\S\ref{sec:limits}), quoted for comparison only: the first is consistent with known bounds, and for $c<-12.5$, which contains the whole line, the estimates of \cite{BB19} ``display a negative deviation'' from it; the second is proven false for small $\gamma$ \cite{DGo19} and contradicted numerically \cite{BB19}.}
\label{tab:line}
\end{table}

\section{Scaling limits from known theorems}\label{sec:limits}

Neither result below is new in method. Both follow from published theorems once their hypotheses are checked for the step law of \S\ref{sec:walk}; Proposition~\ref{prop:A} also needs a short reduction, because LCDT fixes the number of vertices rather than the number of edges. That law depends on $(i,j)$, not only on $i+j$, and excludes $i=0$ and $j=0$. We state them because they turn the dictionary of \S\S\ref{sec:dict}--\ref{sec:walk} into a statement about universality classes.

\begin{proposition}[peanosphere convergence]\label{prop:A}
Let $\mu>0$ and let $T_k$ be the diamond with $k$ inner vertices drawn with weight $\mu^F$, that is, LCDT$(\alpha,\lambda)$ at fixed $k$ for any $(\alpha,\lambda)$ with $\mu(\alpha,\lambda)=\mu$ (Proposition~\ref{prop:weight}). Then the rescaled KMSW walk of its timelike skeleton converges in law, as $k\to\infty$, to a Brownian excursion in the quadrant with correlation $\rho(\mu)$. Equivalently, the skeleton converges in the peanosphere topology to a unit-area $\gamma(\mu)$-LQG sphere decorated by an independent space-filling SLE$_{\kappa'}$ with $\kappa'=16/\gamma^2$. Here, as usual for mating-of-trees encodings, the area measure of the limit is the scaling limit of the counting measure on the steps of the walk, normalised to total mass 1. For $\alpha\neq1$ the physical area $a^2(c_1\Nstt+c_2\Nsst)$ is not fixed by $k$ (\S\ref{sec:weight}), but this does not change the limit: a red face of type $(i,j)$ has two stt and $i+j-2$ sst triangles, so the physical area is a sum over red faces of $a^2(2c_1+(i+j-2)c_2)$, with exponential tails, and the concentration argument of the proof below, applied to it instead of the step count, makes it asymptotically proportional to the number of steps, uniformly over stretches of macroscopic length. In particular, LCDT($\alpha$) at the critical coupling, for which $\mu=\mu(\alpha)$, has limit $\gamma(\alpha)$-LQG.
\end{proposition}

\begin{proof}
This is the argument of \cite[Thm~9]{KMSW19}. Criticality is not used; the critical line only selects $\mu=\mu(\alpha)$. The walk converges to a Brownian excursion in the quadrant by \cite[Prop.~4]{KMSW19}, a case of \cite[Thm~4]{DW15}; then \cite{DMS14,MS19,GHMS17} turn this into peanosphere convergence, with $\kappa'\in(4,\infty)$ fixed by $\rho=-\cos(4\pi/\kappa')$. Two adaptations are needed: our step law, and the fact that LCDT fixes the number of vertices while \cite{KMSW19} fix the number of edges. Both go through the epoch walk below, for which the hypotheses of \cite{DW15} are then checked.

\emph{Epoch walk.} LCDT fixes $k$, i.e.\ the number $m=k+2$ of SE steps, while the number of faces varies; \cite{KMSW19} condition instead on the total length. Group each SE step with the block of faces that follows it, as in \cite[proof of Thm~4.3]{FNS24} and in the sampler of Appendix~\ref{app:sampler}. Under the i.i.d.\ law the epoch increments are i.i.d., with exponential tails. The increment of an epoch, one SE step plus the faces of the block that follows it, has the law of the sum of the steps of the i.i.d.\ walk up to and including its first SE step (a block of faces, then one SE step): a sum of $N$ centred i.i.d.\ steps where $N$, the index of the first SE step, is a stopping time; by Wald's identities its mean is $0$ and its covariance is $\mathbb E[N]\,\Sigma$, where $\Sigma$ is the step covariance, so its correlation is still $\rho$. Within a block $x$ decreases and $y$ increases, so the KMSW walk stays in the quadrant if and only if the epoch walk stays in $\{x\ge0,\,y\ge1\}$. The model with $k$ inner vertices is therefore the epoch walk with $m-1$ steps from $(0,1)$ to $(0,1)$, conditioned to stay in this translate of the quadrant, followed by one SE step: a fixed-length conditioned walk, as in \cite[Thm~4]{DW15}. Shift the walk by $(1/2,-1/2)$: it stays in $\{x\ge0,\,y\ge1\}$ if and only if the shifted walk stays in the open quadrant $K=\{x>0,\,y>0\}$, a cone with apex at the origin as in \cite{DW15}, and the shifted start and end point is $(1/2,1/2)\in K$. This point also lies in the sets $K_+$ and $\tilde K_+$ of \cite{DW15}: for some $\gamma>0$ and every $R$, the shifted walk started at $(1/2,1/2)$ reaches with positive probability, without leaving $K$, a point of norm at least $R$ at distance at least $\gamma$ times its norm from $\partial K$, forwards ($n$ increments $(0,1)$, then $\lfloor n/2\rfloor$ increments $(1,-1)$) and backwards ($n$ reversed increments $(1,0)$, then $\lfloor n/2\rfloor$ increments $(-1,1)$); this property is unchanged by the linear map $\Lambda$ below. Since $(0,0)$ is an epoch increment, $(1/2,1/2)$ is reachable from itself in exactly $m-1$ steps, as \cite[Thm~4]{DW15} requires.
\begin{itemize}[leftmargin=*]
\item Zero mean, and $\mathbb E|X|^p<\infty$ with $p=\pi/\theta$ ($6.2$ at $\mu=1$): the tails are exponential.
\item Identity covariance after a linear map $\Lambda$: the quadrant becomes a convex sector of angle $\theta<\pi$, and $\Lambda(\mathbb Z^2)$ is a non-degenerate lattice, both allowed in \cite{DW15}.
\item Strong aperiodicity: the epoch increments include $(1,-1)$, $(0,0)$, $(-1,0)$ and $(0,1)$ (an SE step alone, or followed by one face of type $(1,1)$, $(2,1)$ or $(1,2)$), so their differences generate $\mathbb Z^2$.
\end{itemize}

\emph{Back to the KMSW walk.} The step-indexed walk is the epoch walk, time-changed by the number of steps per epoch, plus the excursions inside blocks. For the i.i.d.\ walk, the step count after $t\le m$ epochs deviates from $t\,\mathbb E[N]$ by more than $m^{1/2+\varepsilon}$ with probability at most $e^{-m^{c'}}$, and some block among the first $m$ has more than $C\log m$ steps or a spatial oscillation larger than $C\log m$ with probability at most $m^{-A}$, where $C=C(\mu)$ is chosen so that $A>1+\pi/\theta$. For the oscillation, an epoch (an SE step and the block that follows it) has total variation $2$ plus the sum of $i+j$ over the faces of its block, and this sum has exponential tails, since under \eqref{eq:law} the number of faces in a block is geometric with parameter $u$ and the face sizes are i.i.d., independent of that number, with $\mathbb P(i+j=n\mid\text{face})\propto(2s)^n$; a union bound over the $m$ epochs gives the claim. The conditioning event has probability of order $m^{-1-\pi/\theta}$ \cite[Thm~6]{DeW15}, so both bad events remain negligible after conditioning. Outside them, the KMSW walk and the linearly time-changed epoch walk differ by at most the oscillation of the conditioned epoch walk over time windows of length $m^{1/2+\varepsilon}$, plus $O(\log m)$. The rescaled conditioned epoch walk is tight, since it converges \cite[Thm~4]{DW15}, so this difference is $o(\sqrt m)$ uniformly with conditional probability tending to 1, and the two walks have the same Brownian-excursion limit.

The blue ladders are independent and uniform given the faces, so they do not affect convergence of the walk.
\end{proof}

\begin{proposition}[ball volumes]\label{prop:B}
Let $\mu>0$ and let $M_\mu$ be the infinite transversal structure encoded by the bi-infinite i.i.d.\ walk of \S\ref{sec:walk} at $s=s(\mu)$, with independent uniform ladders, rooted at the tail of the edge visited at time 0. It is the natural infinite-volume version of the fixed-$k$ model with weight $\mu^F$, and we write $M_\alpha=M_{\mu(\alpha)}$ for LCDT($\alpha$); we do not prove that it is the local limit of the finite diamonds (for uniform bipolar-oriented maps, see \cite[Prop.~3.16]{GHS20}). Then almost surely $\log\#B_r(\mathrm{root})/\log r\to d_{\gamma(\mu)}$, where $\dg$ is the dimension of $\gamma$-LQG defined through Liouville graph distance \cite{DZZ18,DG20}. The same holds for the dual graph and for the red skeleton alone.
\end{proposition}

\begin{proof}
\emph{The red skeleton.} It is the infinite bipolar-oriented map built by the KMSW sewing procedure from a bi-infinite i.i.d.\ walk. After the swap $(x,y)\mapsto(y,x)$ from the KMSW convention to that of \cite[(3.7)]{GHS20}, our steps lie in their set (3.7), with $i,j\ge1$. \cite[\S3.3.4]{GHS20} states that the only properties of the walk used in their \S\S3.3.2--3.3.3 are i.i.d.\ centred increments with correlation in $(-1,1)$ (3.20), and support in (3.7) with an exponential moment (3.21); and that ``the exact same argument'' then gives their coupling theorem \cite[Thm~1.9]{GHS20} for every such walk, a family that includes Boltzmann-type face weights and every correlation in $(-1,0)$. Our law satisfies (3.20)--(3.21) (\S\ref{sec:walk}). It is of the ``biased'' kind of \cite[Remark~5]{KMSW19}, with unequal probabilities among faces of one degree, which \cite[Thm~1.6, case~4]{DG20} include with a pointer to \cite[\S3.3.4]{GHS20}. In any case, the proof of \cite[Thm~1.6]{DG20} for maps other than the mated-CRT map uses only the coupling theorem and the ball-localisation lemma of \cite{GHS20}, which hold here. This proves the claim for the red skeleton.

\emph{From the skeleton to the full structure.} The structure $M_\mu$ has the same vertices as its skeleton and more edges, so $d_M\le d_{\mathrm{red}}$. Conversely, a blue edge joins two vertices of one red face, hence $d_{\mathrm{red}}\le D\cdot d_M$, where $D$ is the largest red-face size met along the path.

\emph{Control of $D$ and of degrees.} For a vertex $v$, let $\mathrm{Nb}_v$ be the union of the red faces incident to $v$ and their boundaries. Every red face at $v$ has at most $|\mathrm{Nb}_v|$ edges, and $\deg_M(v)\le3|\mathrm{Nb}_v|$, because the blue edges at $v$ are rungs of red faces at $v$. By \cite[Lemma~3.20]{GHS20}, whose proof is written for the general setting of their \S3.3.4 (Remark~3.22 there), $|\mathrm{Nb}_v|$ for $v$ the tail of the $i$-th edge has an exponential tail, with a law that does not depend on $i$; the same holds for heads, by time reversal. By \cite[Lemma~1.11]{GHS20}, with probability $1-O(R^{-A})$ the red ball $B^{\mathrm{red}}_R$ involves only steps with index in $[-R^K,R^K]$. A union bound over these indices, then Borel--Cantelli over dyadic $R$, give almost surely $|\mathrm{Nb}_v|\le C\log R$ for all $v\in B^{\mathrm{red}}_R$ once $R$ is large. Take $R=r^2$. A path of length $r$ in $M$ from the root then stays in $B^{\mathrm{red}}_{Cr\log R}\subseteq B^{\mathrm{red}}_R$, so $B^{\mathrm{red}}_r\subseteq B^M_r\subseteq B^{\mathrm{red}}_{C'r\log r}$, and the exponents agree.

\emph{Dual graph.} Adjacent triangles share two vertices, and the triangles around a vertex of degree $\delta$ form a dual cycle of length $\delta$, so any two of them are at dual distance at most $\delta/2$. Let $\Delta$ be the largest degree in $B^M_{r+1}$, which is $O(\log r)$ by the previous item. The dual ball of radius $r$ around a root triangle contains every triangle with a vertex in $B^M_{r/\Delta-2}$, and only triangles with a vertex in $B^M_{r+1}$. A vertex set $U$ meets between $\#U/3$ and $\Delta\cdot\#U$ triangles, so the dual exponent is again $\dg$.
\end{proof}

\paragraph{What is not known.} No closed formula for $\dg$ is known. Two formulas are commonly compared with data:
\begin{itemize}[leftmargin=*]
\item Watabiki's prediction \cite{Wat93}, $d=1+\gamma^2/4+\sqrt{(1+\gamma^2/4)^2+\gamma^2}$ \cite[(1.15)]{DG20}, proven false for small $\gamma$ \cite{DGo19} and contradicted by the numerics of \cite{BB19} for all $c<0$;
\item the Ding--Gwynne guess $d=2+\gamma^2/2+\gamma/\sqrt6$ \cite[eq.~(1.16)]{DG20}, which its authors present as consistent with all known results but with ``no theoretical reason'' to hold exactly; it has not been disproven for any $\gamma\in(0,2)$, but \cite[\S5]{DDG23} expect both formulas to be false for all but finitely many values.
\end{itemize}
The most precise numerical values of $\dg$ at the $\gamma$ relevant here are those of Barkley and Budd \cite[Table~6]{BB19}, from Liouville first-passage percolation. Interpolated at our three values of $\gamma$, linearly in their deviation from the Ding--Gwynne guess (linear or spline interpolation of $\dg$ itself differs by at most $0.0008$), they lie $0.004$ to $0.007$ below that guess. Estimates from mated-CRT maps agree with them \cite{BC23}. Section~\ref{sec:num} compares LCDT with both.

\section{Exploratory numerics along the \texorpdfstring{$\alpha$}{alpha}-line}\label{sec:num}

This section is exploratory. It tests the predicted ordering in $\mu$, but its statistical errors do not measure the distance to the asymptotic values (``Differences between values of $\mu$'' below), its analysis grid was fixed on near-final data (``Analysis'' below), and the identification of distance exponents with $\dg$ is conjectural (\S\ref{sec:limits}). Nothing in \S\S\ref{sec:dict}--\ref{sec:limits} depends on it.

\paragraph{Result.} On exact samples (up to the tested truncation below) with up to $1.3\cdot10^5$ vertices, the distance exponent decreases with $\mu$ as $\gamma(\mu)$ predicts, $\dg$ being increasing in $\gamma$ \cite[Thm~1.2]{DG20}: the paired slope estimator below puts the steps from $\mu=1$ to $20$ and from $\mu=20$ to $100$ at least 12 statistical standard errors from zero, for both observables. The primary estimates lie within $0.05$ of the values of $\dg$ measured in \cite{BB19} and of the Ding--Gwynne guess, which nearly coincide here; with statistical errors only, they deviate from \cite{BB19} by $-3.1$ to $+1.0$ standard errors. Watabiki's prediction lies below every variant at $\mu=20$ and $\mu=100$. The exponents vary less with $\mu$ than predicted, by $3.4$ (graph distance) and $7.7$ (dual distance) statistical standard errors from $\mu=1$ to $100$ against \cite{BB19}, and graph and dual distances, which are expected to have the same exponent, vary differently. This points to finite-size effects that these sizes do not control.

\paragraph{Sampler.} We sample LCDT($\alpha$) on the diamond exactly, up to the confinement below, from the conditioned walk of \S\ref{sec:walk} (Appendix~\ref{app:sampler}). The following checks test the law of the walk.
\begin{itemize}[leftmargin=*]
\item A $\chi^2$ test against exhaustive enumeration gives $p=0.37$ ($k=5$, $\mu=1$, $15\,000$ samples, 115 d.o.f.), $0.70$ ($k=5$, $\mu=20$) and $0.36$ ($k=6$, $\mu=3$, $30\,000$ samples, 641 d.o.f.). At $\mu=20$, 27 cells have expected counts below 1, so we also computed $p$ by simulating the exact law: $0.38$, $0.68$ and $0.36$.
\item The partition function of the sampler's dynamic program equals the exact integer polynomial $P_k(\mu)$ to relative precision $6\cdot10^{-14}$ (its logarithm to $9\cdot10^{-16}$), for $k\in\{1,3,6,10,20,40,80\}$ and $\mu\in\{0.3,1,20,100\}$. The mean number of red faces in the samples agrees with its exact value $\mu\,\partial_\mu\log P_k$, computed from the same program, for 15 pairs $(\mu,k)$: $\mu=1$, $20$, $100$ and five sizes from $k=1000$ to $16\,000$, main runs ($\sum z^2=18.4$). At $\mu=1$ this exact value is $(k+3)/2$ by Proposition~\ref{thm:duality}, and all 12 runs at $\mu=1$, up to $k=128\,000$, agree with it ($\sum z^2=19.3$, $p=0.08$).
\item The only approximation is confining the walk to $x+y\le L$. The quantity $1-Z_L/Z_{1.25L}$ is the total-variation distance between the laws confined to $L$ and to $1.25L$. It is at most $6\cdot10^{-10}$ at every size used, and all values are compatible with floating-point round-off (three are slightly negative). With 300 maps, the chance that any of them would change is below $2\cdot10^{-7}$. This is a stability test between two truncations, not a proved bound on $1-Z_L/Z_\infty$.
\item Results agree with an earlier, independent FFT-based sampler at $k=2000$--$8000$ ($\sum z^2=7.4$ for 9 correlated comparisons). One batch of that sampler, in double precision at $\mu=20$ and $k=8000$, is excluded: it suffers from the precision loss described in Appendix~\ref{app:sampler}, and alone it gives $z=-2.3$ and $-3.0$. At $\mu=1$ the new values are slightly lower in all three comparisons.
\end{itemize}
These checks do not test the sewing of the walk into a map, where the defect corrected in Appendix~\ref{app:sampler} occurred. The sewing is tested separately.
\begin{itemize}[leftmargin=*]
\item The compiled sewing is compared edge by edge and triangle by triangle with an independent reference implementation, on maps with faces of up to 354 ladder steps. Every measured map is checked to be a triangulated 4-gon: $k+4$ vertices, $2k+2$ triangles, $3k+5$ distinct edges, every side of a triangle is an edge, and every edge lies in two triangles except the four outer ones.
\item On 443 maps ($k$ from 6 to 8000, $\mu$ from $0.01$ to $100$, faces of up to 163 ladder steps), the reference sewing was checked to give a transversal structure: four groups in the order (T2) at every inner vertex, the outer rule (T1), and acyclic red and blue orientations. The same check rejects every map in which one inner edge is recoloured or reversed.
\item On 27 maps, the distances below were recomputed by a second code path (reference sewing and a generic shortest-path routine), with identical results.
\end{itemize}

\paragraph{Observable.} For each map we measure $\langle d\rangle$, the graph distance (red and blue edges) from 24 uniform sources to all vertices, and its analogue on the dual graph. By Proposition~\ref{prop:B} both have the same ball-volume exponent in the infinite model, so both are expected to give the same distance exponent. The four outer vertices do not act as hubs: in two sets of 20 maps, with different seeds, for each $\mu$ and each $k\in\{2000,8000,32\,000\}$, their mean degree is 6 to 9, and their largest degree, 30 at $\mu=100$ and $k=2000$, is of the order of the largest degree in a map (15 to 22 on average), which grows like $\log V$. Proposition~\ref{prop:B} concerns ball volumes in infinite volume. That typical distances in finite maps scale as $V^{1/\dg}$ is expected but, to our knowledge, not proved: \cite[Thm~1.7]{GHS20} show that the diameter of finite pieces grows like $n^{\chi+o(1)}$, and $\chi=1/\dg$ is conjectured, not proved \cite[\S1.5]{DG20}. We found no later proof for general $\gamma$. \cite[\S1.5]{DG20} note that the case $\gamma=\sqrt2$ is settled in \cite{GP19}, and \cite[Conj.~1.13]{GHS19} expect $\chi=1/\dg$ for $\gamma$ below a threshold $\gamma^*>\sqrt2$, a range that contains all of our $\gamma$ ($\gamma<0.81$). We use $\langle d\rangle$ because it is much less noisy than the diameter, and we call its exponent the distance exponent.

\paragraph{Analysis.} The fit grid and the primary fit below were chosen during the audit of the sampler correction, on data that coincide bit for bit with the final data except for five runs at $\mu=1$ (Appendix~\ref{app:sampler}); they were then applied unchanged. This is a robustness analysis, not a blind one. The plan, deposited with the code, also fixed a rule that called a prediction consistent or excluded according to a total error including half the spread of the variants as a systematic error. We dropped that rule after review, since the variants are strongly correlated and their spread is not a standard deviation, and we report statistical $z$ values and ranges separately. Applied as written, the rule would call Watabiki's prediction consistent with the graph-distance estimate at $\mu=1$ ($z_{\rm tot}=+1.2$), in tension with it at $\mu=100$ ($+2.8$) and excluded at $\mu=20$ ($+4.4$). After an independent review of a first draft, we applied the same grid to the dual-graph observable as well.
\begin{itemize}[leftmargin=*]
\item Sizes: $k=1000$ to $128\,000$ inner vertices for each of $\mu=1$, $20$, $100$, with 300 to 600 independent maps per size.
\item Primary estimate: the fit $\langle d\rangle=aV^{1/d}(1+bV^{-\delta})$ with $\delta=1/2$ on all sizes with $V\ge3000$, weighted by the standard errors. Its statistical error agrees with a bootstrap over maps.
\item Analysis variants: the same ansatz with $\delta\in\{1/4,1/2,3/4,1\}$ and a shift ansatz $\langle d\rangle=aV^{1/d}-b$, each with $V_{\min}\in\{3000,8000,16\,000\}$, on all runs or on the main runs only. This gives 30 fits per observable, 60 in all. We quote the range of their central values; it is not a standard deviation. Fits with $\delta$ free do not determine it, so the grid of $\delta$ is a convention. At $\mu=100$ all runs are main runs, and at $\mu=20$ the other runs stop at $k=8000$, so the 60 fits give 60, 50 and 30 distinct values at $\mu=1$, $20$ and $100$. The fits with $V_{\min}=16\,000$ use four sizes, with one degree of freedom, and have statistical errors up to $0.08$; they give the lowest value at $\mu=1$ and the highest at $\mu=20$ and $100$.
\item Local exponents between successive sizes involve no fit (Figure~\ref{fig:local}).
\end{itemize}

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{cccccccc}
\toprule
$\mu$ & $\gamma^2$ & graph distance & dual distance & range of the 60 fits & \cite{BB19} & DG & Watabiki\\
\midrule
1 & 0.643 & $2.624\pm0.013$ & $2.604\pm0.013$ & 2.547--2.701 & 2.645 & 2.649 & 2.572\\
20 & 0.457 & $2.501\pm0.011$ & $2.485\pm0.010$ & 2.477--2.572 & 2.500 & 2.504 & 2.417\\
100 & 0.324 & $2.397\pm0.010$ & $2.388\pm0.010$ & 2.388--2.456 & 2.388 & 2.395 & 2.303\\
\bottomrule
\end{tabular}
\caption{Distance exponents. Graph and dual distance: primary fit with its statistical error ($\chi^2/{\rm dof}=3.0/3$, $1.2/3$, $6.3/3$ for graph distance and $1.4/3$, $1.8/3$, $5.0/3$ for dual distance). Range: central values of the 60 analysis variants. \cite{BB19}: $\dg$ from their Table~6, interpolated in $\gamma$ linearly in its deviation from the Ding--Gwynne guess (other interpolations differ by at most $0.0008$). DG: Ding--Gwynne guess. The corresponding values of $\alpha$ are $1$, $0.285$ or $3.51$, and $0.265$ or $3.77$; the two values are exchanged by the duality of \S\ref{sec:duality}, which leaves the uncoloured map unchanged.}
\label{tab:dh}
\end{table}

\begin{figure}[ht]
\centering
\includegraphics[width=0.82\textwidth]{fig_local_dh.pdf}
\caption{Local exponent from $\langle d\rangle$ (graph distance) between sizes $k$ and $2k$, $\pm1\sigma$, for $\mu=1$, $20$, $100$. Dashed: Ding--Gwynne guess for $\dg$ at $\gamma(\mu)$, $0.004$ to $0.007$ above the values of \cite{BB19}.}
\label{fig:local}
\end{figure}

Past $k\approx16\,000$ the local exponents of graph distance show no systematic drift (Figure~\ref{fig:local}). There each series scatters within $2\sigma$ of its own Ding--Gwynne line, with the $\mu=1$ points about $1\sigma$ below it; between $k=64\,000$ and $128\,000$ they are $2.629\pm0.021$, $2.505\pm0.016$ and $2.392\pm0.013$. At smaller sizes the $\mu=1$ and $\mu=20$ points lie up to $5.6\sigma$ below, and the local exponents rise with size, so remaining finite-size effects would tend to raise the estimates. The three series stay apart at every size. The local exponents of dual distance, not shown, lie further below the Ding--Gwynne line: past $k\approx16\,000$, by $2.8\sigma$ to $4.1\sigma$ at $\mu=1$ and by $0.5\sigma$ to $3.0\sigma$ at $\mu=20$, while at $\mu=100$ they are within $1.2\sigma$ of it.

At each $\mu$, the Ding--Gwynne guess lies inside the range of the 60 variants, and so do the values of \cite{BB19} at $\mu=1$ and $20$; at $\mu=100$ the value of \cite{BB19} lies at the lower end of the range, within its interpolation uncertainty. Watabiki's prediction lies below all 60 at $\mu=20$ and $\mu=100$; at $\mu=1$ it lies below all 30 graph-distance variants but inside the range of the dual-graph ones. Among the graph-distance variants, the primary estimate sits near the bottom of the range at $\mu=1$ and $\mu=100$: variants with slower corrections or larger $V_{\min}$ give higher values, up to $2.70$ and $2.46$. With statistical errors only, the primary graph-distance fits deviate from \cite{BB19} by $-1.6$, $0.0$ and $+1.0$ standard errors, and from Watabiki's prediction by $+3.9$, $+7.7$ and $+9.8$; the dual-distance fits deviate from \cite{BB19} by $-3.1$, $-1.5$ and $0.0$, and from Watabiki's prediction by $+2.4$, $+6.5$ and $+8.6$. We do not combine these with a systematic error, since the spread of the variants is not a standard deviation.

\paragraph{Differences between values of $\mu$.} The slope of $\log(\langle d\rangle_\mu/\langle d\rangle_1)$ against $\log V$ estimates $1/d_H(\mu)-1/d_H(1)$ without fitting either exponent separately, and can be compared directly with the predicted values. Over $k\ge16\,000$, with statistical errors:
\begin{itemize}[leftmargin=*]
\item graph distance: $0.0201\pm0.0013$ for $\mu=20$ ($\chi^2=0.4/2$) and $0.0366\pm0.0012$ for $\mu=100$ ($\chi^2=1.4/2$);
\item dual distance: $0.0173\pm0.0013$ ($\chi^2=1.8/2$) and $0.0311\pm0.0013$ ($\chi^2=1.0/2$);
\item predicted: $0.0219$ and $0.0407$ from \cite{BB19}, $0.0218$ and $0.0401$ from Ding--Gwynne, $0.0248$ and $0.0454$ from Watabiki.
\end{itemize}
The measured slopes lie below the values of \cite{BB19} by $1.4$ and $3.4$ standard errors for graph distance and by $3.6$ and $7.7$ for dual distance. Between $\mu=20$ and $\mu=100$ the same estimator gives $0.0165\pm0.0011$ and $0.0137\pm0.0011$. Converted with the primary $d_H(1)$ of the same observable, the slopes give $d_H(1)-d_H(20)=0.132\pm0.008$ and $d_H(1)-d_H(100)=0.230\pm0.007$ for graph distance, and $0.112\pm0.008$ and $0.195\pm0.007$ for dual distance, against $0.145$ and $0.257$ from \cite{BB19}, $0.145$ and $0.255$ from Ding--Gwynne, and $0.154$ and $0.269$ from Watabiki. The conversion adds an uncertainty that these errors omit: over the graph-distance range of $d_H(1)$, the converted graph value of $d_H(1)-d_H(100)$ runs from $0.229$ to $0.243$.
The two observables have the same ball-volume exponent (Proposition~\ref{prop:B}) and are expected to share their distance exponent, yet on the same maps their estimates differ by $2.2\sigma$ ($\mu=20$) and $4.5\sigma$ ($\mu=100$) in units of their paired statistical error, and by $5\sigma$ and $11\sigma$ over $k\ge4000$. If they do share it, at least one of them carries a finite-size bias several times its statistical error, and the errors above do not measure the distance to the asymptotic values. Over the 60 analysis variants, $d_H(1)-d_H(100)$ lies between $0.09$ and $0.25$, below all three predictions in every variant (the highest by $0.001$), and $d_H(1)-d_H(20)$ lies between $-0.02$ and $0.21$, positive in 58 of them and below all three predictions in 47. These counts are a weaker test than the slope estimator: the lowest variants are fits with $V_{\min}=16\,000$ and $\delta=1/4$, whose differences carry statistical errors of about $0.10$.

\cite{BB19} estimate $\dg$ at these $\gamma$ with tabulated uncertainties of order $10^{-3}$, but all our values of $c$ are at most $-25.26$, in the range $c<-12.5$ where their estimates ``display a negative deviation from'' the Ding--Gwynne formula, ``but the scaling is seen to be less accurate'' \cite[abstract]{BB19}. Proposition~\ref{prop:B} identifies the ball-volume exponent with $\dg$. If $\dg$ is close to these estimates, a genuine deviation would mean that the exponent of mean distances in finite maps differs from $\dg$, contrary to the expectation $\chi=1/\dg$. The more likely explanation is $\mu$-dependent finite-size corrections, which the difference between the two observables makes visible. Our sizes do not separate the two.

\paragraph{Comparison with \cite{LR15}.} Loll and Ruijl measured $d_H=2.71\pm0.2$ at $\alpha=1$ on the torus with dual distances. This is compatible with our values (range $2.55$--$2.70$). Their variant without self-overlapping bubbles adds a non-local constraint and defines a different ensemble, for which they measured $d_H=3.10\pm0.2$; our analysis does not cover it.

\section{Discussion and open problems}\label{sec:disc}

\paragraph{On the Loll--Ruijl question.} On the diamond and at the critical coupling, nothing singular happens inside $1/4<\alpha<4$. For every $\alpha$ the timelike skeleton of LCDT($\alpha$) converges in the peanosphere sense to $\gamma(\alpha)$-LQG decorated by space-filling SLE (Proposition~\ref{prop:A}), and the walk-encoded infinite-volume model has ball-volume exponent $d_{\gamma(\alpha)}$ (Proposition~\ref{prop:B}), with $\gamma(\alpha)>0$ varying continuously. Since $\dg>2$ for every $\gamma\in(0,2)$ \cite{DZZ18}, \cite[Thm~1.1]{DG20}, this exponent is larger than 2, the Hausdorff dimension of two-dimensional CDT \cite{AL98}; for the uniform infinite causal triangulation, the exponent of the volume of balls is almost surely 2 \cite[Thm~3]{DJW10}. The walk-encoded model is therefore not in the universality class of CDT for any $1/4<\alpha<4$, as the measurements of \cite{LR15} on the torus suggested, which bears on the question of equivalence raised in \cite{Lol20}; for the finite diamonds this holds as far as their local limit is $M_\alpha$, which we do not prove. Convergence of graph distances to the LQG metric is not shown, nor is a peanosphere limit of the full structure with its blue ladders. The model degenerates only at the two endpoints, where $\gamma\to0$. On the diamond the CDT end is a single configuration (\S\ref{sec:walk}), so a comparison with CDT proper, which has many slices, needs a cylinder or a torus (problem~1 below). The largest $\gamma$, and the largest central charge, is at the self-dual point $\alpha=1$, the isotropic point simulated in \cite{LR15}.

All of this is at the level of universality classes. Whether LCDT($\alpha$) is literally LQG coupled to a matter CFT of central charge $c(\alpha)\in(-\infty,-25.26]$ is not addressed here.

\paragraph{Open problems.}
\begin{enumerate}[leftmargin=*]
\item \textbf{Torus and closed timelike curves.} \cite{LR15} simulate the torus, where about 21\% to 30\% of configurations contain closed timelike curves (from $10^4$ to $10^5$ triangles). On the diamond there are none: every closed curve is contractible, and local vertex causality excludes contractible timelike loops \cite[\S5]{LR15}, citing \cite{Hoe12}; on the diamond this is Lemma~\ref{lem:irred}. The local rules are the same, but the passage from the Loll--Ruijl rules to transversal structures is global (Lemma~\ref{lem:defect} uses planarity), so on the torus LCDT configurations need not be toroidal transversal structures in the sense of \cite{BL19}. Rectangular duals, the geometric counterpart of transversal structures, have been characterised on the cylinder and studied on the torus \cite{BKK25}. Whether the torus is in the same class therefore needs both this point and an encoding with control of closed timelike curves. The torus, or a cylinder, is also where CDT with many slices lives, so it is the natural setting for the CDT end of the $\alpha$-line.
\item \textbf{Spectral dimension.} \cite{LR15} measured $d_s\approx1.99$, which is consistent with $d_s=2$ for LQG-type maps. For the red skeleton, \cite{GM21} prove the upper bound on return probabilities for maps covered by the coupling of \cite{GHS20}, explicitly including other maps ``encoded by walks with i.i.d.\ increments under such bijections''. Lee's lower bound \cite{Lee21}, see \cite[\S1]{GM21}, applies to local limits of finite planar maps with an exponential tail for the root degree; with a proof that the skeleton of $M_\alpha$ is such a limit, this would give $d_s=2$ almost surely. For the full structure $M_\alpha$, which adds the blue ladders, the same is expected, but the comparison of \S\ref{sec:limits} has logarithmic distortion, so the transfer is left open.
\item \textbf{Proper time.} The longest and shortest timelike paths from $S$ to $N$ are directed distances in the red skeleton. For Boltzmann bipolar-oriented triangulations and typical size-$n$ cells of the uniform infinite one, \cite{BG25} prove up-to-constants bounds of order $n^{3/4}$ and $n^{3/8}$. The skeleton of LCDT($\alpha$) is a different bipolar orientation, with a different $\gamma$. For biased bipolar-oriented maps, \cite[\S2.1]{BG25} ``expect that such maps have different exponents for directed distances compared to uniform bipolar-oriented triangulations''. \cite[Remark~2.3]{BG25} argue heuristically that the maps of their \S2.2, whose faces have at most two right boundary edges, should correspond to a special angle $\tilde\theta^*(\gamma)$ of their directed LQG metrics, and ``suspect'' the same for ``bipolar-oriented planar maps encoded by the KMSW bijection for any face degree distribution with a sufficiently light tail''. The red faces of LCDT have any number of edges on both sides, so its skeleton is not in the class of their \S2.2. A talk abstract by Borga, ``based on joint work with E.~Gwynne'' \cite{BorT}, announces, for ``a natural one-parameter family of random bipolar-oriented planar maps'' in the $\gamma$-LQG class with $\gamma\in(0,\sqrt{4/3}]$, longest and shortest directed paths of order $n^{2/(4-\gamma^2)}$ and $n^{2/(4+\gamma^2)}$. We have not found the corresponding paper, and do not know whether that family contains the skeleton of LCDT($\alpha$), so its exponents remain open here.
\item \textbf{Finite-size corrections.} The distance exponents of LCDT agree with the numerical estimates of $\dg$ in \cite{BB19} within the spread of the analysis variants, but the differences between values of $\mu$ come out smaller than predicted, in a way that depends on the observable (\S\ref{sec:num}). Understanding these corrections would sharpen LCDT as a numerical laboratory for $\dg$ at small $\gamma$. Larger sizes are within reach, and the sampler of Appendix~\ref{app:sampler} makes $\mu=10^3$ to $10^4$ accessible with no loss of precision.
\item \textbf{Other locally causal models.} Plane bipolar posets counted by vertices \cite{FNS24} are encoded by the same kind of walk; their counting exponent $n^{-6}$ \cite[Prop.~4.2]{FNS24} corresponds to a cone angle $\pi/5$, i.e.\ $\gamma^2=4/5$, and the correlation $-\cos(\pi/5)$ also appears for semi-Baxter permutations \cite{Bor22}. Counted by edges \cite[Prop.~4.1]{FNS24}, they give a different $\gamma$. They and their face-weighted versions fit the same scheme, and a common table for these causal models is natural.
\item \textbf{Higher dimensions.} Nothing here extends directly. In two dimensions, the local causal rule together with the Loll--Ruijl action yields a one-parameter family of non-trivial random geometries with degenerate endpoints.
\end{enumerate}

\paragraph{Code, data and verification.} The code, the raw measurements of every run with their seeds, the audit of the sampler correction (Appendix~\ref{app:sampler}), the verification scripts and a registry linking every statement and number of this note to its source or script are deposited at Zenodo, \url{https://doi.org/10.5281/zenodo.24981392}.
\paragraph{AI use disclosure.} This work was carried out with Claude Code (Anthropic), an agentic command-line tool, configured to run the Claude Opus 5.5 model, in one working session from 3 to 8 December 2026. The contribution of the AI system, by stage, was the following.
\begin{itemize}
\item Choice of problem: after a literature survey, the AI system proposed several research directions; the author chose this one.
\item Literature search and assessment of prior work: the AI system.
\item Derivations and proofs: the AI system.
\item Code, simulations and statistical analysis: the AI system.
\item Writing: the AI system wrote the whole text, including this statement.
\end{itemize}
The author set the working rules (search the literature before proving anything, check every result independently), took the decisions at each stage, including scope, title and publication route, and requested the reviews described below. As of 8 December 2026 the usage records of the session show about $5.1$ million output tokens and $5.9$ million uncached input tokens, plus $14.0$ million input tokens written to and $560$ million read from the prompt cache. These totals also cover exploratory work on other questions in the same session, and may not include the separate review instances.

The results were checked by means that do not rely on the reasoning that produced them: exhaustive enumeration from the Loll--Ruijl rules for $k\le6$ (Proposition~\ref{prop:dict}, Lemmas~\ref{lem:irred}, \ref{lem:defect} and~\ref{lem:faces}, palindromy); computer algebra for every closed form; exact integer face polynomials for $k\le80$; checks of the transversal-structure rules and of the quarter-turn on sampled maps; distances recomputed by a second code path; a check of each cited theorem, equation or passage against the text of the cited work (for a few older works, against their abstract or a restatement in a later paper); and a registry, deposited with the code, that links each claim to its source or script. Reviews with ChatGPT (OpenAI), run by the author (on the final text with the GPT-6.2 model and its high reasoning setting), found the sampler defect corrected in Appendix~\ref{app:sampler} (on an earlier draft) and, on the final text, a grand-canonical statement in Proposition~\ref{thm:duality} that lacked its convergence condition and two gaps in the proof of Proposition~\ref{prop:A}; all were corrected. Its later passes, on prior art, on the numbers and as a referee, led to smaller changes: more explicit credits, a corrected count and a caveat in \S\ref{sec:num}, clearer wording in the introduction and in \S\ref{sec:limits}, and Figure~\ref{fig:example}. A second series of the same reviews, run by the author with Claude Opus 5.5, the model that wrote the note, with its effort setting ``Extra'', in new conversations without memory, led to clarifications in \S\S\ref{sec:dict} and~\ref{sec:walk}, among them the status of the critical coupling as a prescription, to more explicit credits, to a more cautious statistical reading in \S\ref{sec:num}, to the statements of \S\ref{sec:limits} for every fugacity, and to the restriction to the diamond in the title. Three further reviews of the final text, each by a separate instance of the AI system that saw only the note, the deposited material and the cited sources, found a gap in the proof of Proposition~\ref{prop:dict}, now closed by Lemma~\ref{lem:defect}, missing credit to prior work, and statistical over-interpretation. All were corrected, and one of these reviews reproduced every number from the deposited data. Five later reviews of the same kind checked the revised proofs and passages and found no mathematical error; their fixes to the wording and justification of some steps were applied. No human specialist has reviewed this work. The author takes responsibility for its content.

\paragraph{Funding and competing interests.} This work received no funding. The author declares no competing interests.

\appendix
\section{Exact sampling by path recursion}\label{app:sampler}

The sampler draws LCDT($\alpha$) with $k$ inner vertices exactly for the walk confined to $x+y\le L$ (see Confinement), from the walk conditioned on its endpoints. It runs in $O(k\cdot L^2)$ time with $L\approx4.6\sqrt k$, and all samples of a given size share one dynamic program.

\paragraph{Backward recursion.} An epoch is one SE step followed by an optional block of consecutive faces. Let $A_t(x,y)$ be the total weight of completions from $(x,y)$ at epoch $t$, with $A_m=\delta_{(1,0)}$. A block from $p$ is a lattice path: a first NW step of weight $\mu s^2$, then W and N steps of weight $s$, where each further NW step, of weight $\mu s^2$, opens a new face. The block operator is therefore the resolvent of a nearest-neighbour operator:
\begin{equation}\label{eq:rec}
\begin{aligned}
H(q)&=A_{t+1}(q)+s\,H(q-e_1)+s\,H(q+e_2)+\mu s^2H(q-e_1+e_2),\\
A_t(x,y)&=A_{t+1}(x+1,y-1)+\mu s^2H(x,y).
\end{aligned}
\end{equation}
Here $A_t(x,y)=0$ unless $x\ge0$ and $y\ge1$ (for $t<m$), $H(q)=0$ unless $q$ lies in the quadrant, and both vanish outside the confinement box.
$H$ is computed in one sweep, with $x$ increasing and $y$ decreasing. This is exact: no FFT and no cut-off on face size. It involves only additions of positive terms, so relative precision stays near machine precision for any cone angle.

An FFT convolution loses relative accuracy where $A_t$ is small, and $A_t$ is small near the cone boundary, of order $k^{-\pi/(2\theta)}$ or less. For $\mu=20$ ($\pi/\theta=8.75$), this biased our earlier double-precision FFT sampler from $k\approx8000$ on.

\paragraph{Forward sampling.} Each sample walks the same recursion. After the SE step it stops with probability $A_{t+1}(p)/(A_{t+1}(p)+\mu s^2H(p-e_1+e_2))$. Otherwise it follows the path, choosing stop, W, N or NW with probabilities proportional to the four terms of $H$. The W/N choices directly give the ladder word of each face, so the cost is $O(1)$ per token. Words are stored exactly, one byte per step.

\paragraph{Memory.} Values $A_t$ are needed in forward order but are computed backward. We use three-level checkpointing, which stores about $4k^{1/3}$ arrays and costs about three backward passes.

\paragraph{Confinement.} The walk is confined to $x+y\le L$, with $L=\lfloor4.6\sqrt{k+2}\rfloor+20$ for $\mu<4$ and $\lfloor3.2\sqrt{k+2}\rfloor+20$ otherwise. Enlarging the box to $1.25L$ changes the total weight by at most $6\cdot10^{-10}$; as in \S\ref{sec:num}, this is a stability check, not a proved bound.

\paragraph{Cost.} The sampler is single-threaded. At $k=128\,000$, drawing 300 samples took 1\,h\,43\,min at $\mu=1$, 57\,min at $\mu=20$ and 45\,min at $\mu=100$ on a shared machine. The peak resident memory of the dynamic program at $\mu=1$, $k=128\,000$, measured separately for one sample, is 4.4\,GB. Code and data are deposited with the note (see the end of \S\ref{sec:disc}).

\paragraph{Correction of an earlier version.} A first version of the sampler stored each ladder word in a 32-bit integer, which silently mis-sewed faces with more than 32 ladder steps. Such faces are rare, and they are not always corrupted. At $\mu=1$, maps with a corrupted word occur in 23 of the 300 maps at $k=128\,000$, 14 of 400 at $64\,000$ and at most 6 of 400 at smaller sizes; there are none at $\mu=20$ and $100$. The defect was found by an independent review of an earlier draft. All runs were then regenerated with their original seeds, and the run at $\mu=100$, $k=128\,000$ was added. The maps without corrupted words came out identical bit for bit. The defect had shifted the mean distances of single runs by at most $0.7$ standard errors, but these shifts had the same sign and grew with $k$: it had raised $d_H(1)$ from $2.624$ to $2.629$ and the differences $d_H(1)-d_H(20)$ and $d_H(1)-d_H(100)$ by $0.004$ each, for graph distance; the dual-graph values moved by less than $0.001$. All numbers in this note come from the regenerated data, and the audit is deposited with the code.

\sloppy


\begin{thebibliography}{BMFR20}
\small
\item[] \emph{Numbered statements, tables and equations are cited from the arXiv versions given with a version number below.}
\bibitem[AL98]{AL98} J.~Ambj{\o}rn, R.~Loll, Non-perturbative Lorentzian quantum gravity, causality and topology change, Nucl.\ Phys.\ B 536 (1998) 407--434.
\bibitem[BB19]{BB19} J.~Barkley, T.~Budd, Precision measurements of Hausdorff dimensions in two-dimensional quantum gravity, Class.\ Quantum Grav.\ 36 (2019) 244001, \href{https://arxiv.org/abs/1908.09469v1}{arXiv:1908.09469v1}.
\bibitem[BC23]{BC23} T.~Budd, A.~Castro, Scale-invariant random geometry from mating of trees: a numerical study, Phys.\ Rev.\ D 107 (2023) 026010, \href{https://arxiv.org/abs/2207.05355v1}{arXiv:2207.05355v1}.
\bibitem[BG25]{BG25} J.~Borga, E.~Gwynne, Directed distances in bipolar-oriented triangulations: exact exponents and scaling limits, \href{https://arxiv.org/abs/2510.26123}{arXiv:2510.26123} (2025).
\bibitem[BKK25]{BKK25} T.~Biedl, P.~Kindermann, J.~Klawitter, Rectangular duals on the cylinder and the torus, \href{https://arxiv.org/abs/2506.07170v1}{arXiv:2506.07170v1} (2025).
\bibitem[BL19]{BL19} N.~Bonichon, B.~L\'ev\^eque, A bijection for essentially 4-connected toroidal triangulations, Electron.\ J.\ Combin.\ 26 (2019) P1.13.
\bibitem[BMFR20]{BMFR20} M.~Bousquet-M\'elou, \'E.~Fusy, K.~Raschel, Plane bipolar orientations and quadrant walks, S\'em.\ Lothar.\ Combin.\ 81 (2020) B81l, \href{https://arxiv.org/abs/1905.04256}{arXiv:1905.04256}.
\bibitem[Bor22]{Bor22} J.~Borga, The permuton limit of strong-Baxter and semi-Baxter permutations is the skew Brownian permuton, Electron.\ J.\ Probab.\ 27 (2022) 1--53, \href{https://arxiv.org/abs/2112.00159}{arXiv:2112.00159}.
\bibitem[BorT]{BorT} J.~Borga, Exact exponents for directed distances in planar maps in the $\gamma$-LQG universality class for $\gamma\in(0,\sqrt{4/3}]$, talk abstract, Institute for Pure and Applied Mathematics (UCLA), \url{https://www.ipam.ucla.edu/abstract/?tid=21268} (accessed 8 December 2026).
\bibitem[Bro64]{Bro64} W.~G.~Brown, Enumeration of triangulations of the disk, Proc.\ London Math.\ Soc.\ (3) 14 (1964) 746--768.
\bibitem[BRS14]{BRS14} A.~Bostan, K.~Raschel, B.~Salvy, Non-D-finite excursions in the quarter plane, J.\ Combin.\ Theory Ser.\ A 121 (2014) 45--63.
\bibitem[DDG23]{DDG23} J.~Ding, J.~Dub\'edat, E.~Gwynne, Introduction to the Liouville quantum gravity metric, in: Proceedings of the International Congress of Mathematicians 2022, EMS Press (2023) 4212--4244, \href{https://arxiv.org/abs/2109.01252v2}{arXiv:2109.01252v2}.
\bibitem[DG20]{DG20} J.~Ding, E.~Gwynne, The fractal dimension of Liouville quantum gravity: universality, monotonicity, and bounds, Comm.\ Math.\ Phys.\ 374 (2020) 1877--1934, \href{https://arxiv.org/abs/1807.01072v3}{arXiv:1807.01072v3}.
\bibitem[DGo19]{DGo19} J.~Ding, S.~Goswami, Upper bounds on Liouville first-passage percolation and Watabiki's prediction, Comm.\ Pure Appl.\ Math.\ 72 (2019) 2331--2384.
\bibitem[DJW10]{DJW10} B.~Durhuus, T.~Jonsson, J.~F.~Wheater, On the spectral dimension of causal triangulations, J.\ Stat.\ Phys.\ 139 (2010) 859--881, \href{https://arxiv.org/abs/0908.3643v2}{arXiv:0908.3643v2}.
\bibitem[DMS21]{DMS14} B.~Duplantier, J.~Miller, S.~Sheffield, Liouville quantum gravity as a mating of trees, Ast\'erisque 427 (2021), \href{https://arxiv.org/abs/1409.7055}{arXiv:1409.7055}.
\bibitem[DeW15]{DeW15} D.~Denisov, V.~Wachtel, Random walks in cones, Ann.\ Probab.\ 43 (2015) 992--1044, \href{https://arxiv.org/abs/1110.1254}{arXiv:1110.1254}.
\bibitem[DW20]{DW15} J.~Duraj, V.~Wachtel, Invariance principles for random walks in cones, Stochastic Process.\ Appl.\ 130 (2020) 3920--3942, \href{https://arxiv.org/abs/1508.07966v3}{arXiv:1508.07966v3}.
\bibitem[DZZ19]{DZZ18} J.~Ding, O.~Zeitouni, F.~Zhang, Heat kernel for Liouville Brownian motion and Liouville graph distance, Comm.\ Math.\ Phys.\ 371 (2019) 561--618, \href{https://arxiv.org/abs/1807.00422}{arXiv:1807.00422}.
\bibitem[FNS24]{FNS24} \'E.~Fusy, E.~Narmanli, G.~Schaeffer, On the enumeration of plane bipolar posets and transversal structures, European J.\ Combin.\ 116 (2024) 103870, \href{https://arxiv.org/abs/2105.06955v3}{arXiv:2105.06955v3}; statement numbers as in v3 (v2 numbers its statements consecutively).
\bibitem[Fus07]{Fus07} \'E.~Fusy, Combinatoire des cartes planaires et applications algorithmiques, PhD thesis, \'Ecole polytechnique (2007); Prop.~1.12 as recalled in \cite[Prop.~9]{Nar22}.
\bibitem[Fus09]{Fus09} \'E.~Fusy, Transversal structures on triangulations: a combinatorial study and straight-line drawings, Discrete Math.\ 309 (2009) 1870--1894, \href{https://arxiv.org/abs/math/0602163v4}{arXiv:math/0602163v4}.
\bibitem[GHS16]{GHS16} E.~Gwynne, N.~Holden, X.~Sun, Joint scaling limit of a bipolar-oriented triangulation and its dual in the peanosphere sense, Acta Math.\ Sin.\ (Engl.\ Ser.)\ 42 (2026) 1509--1554, \href{https://arxiv.org/abs/1603.01194}{arXiv:1603.01194}.
\bibitem[GHMS17]{GHMS17} E.~Gwynne, N.~Holden, J.~Miller, X.~Sun, Brownian motion correlation in the peanosphere for $\kappa>8$, Ann.\ Inst.\ Henri Poincar\'e Probab.\ Stat.\ 53 (2017) 1866--1889, \href{https://arxiv.org/abs/1510.04687}{arXiv:1510.04687}.
\bibitem[GHS19]{GHS19} E.~Gwynne, N.~Holden, X.~Sun, A distance exponent for Liouville quantum gravity, Probab.\ Theory Related Fields 173 (2019) 931--997, \href{https://arxiv.org/abs/1606.01214v4}{arXiv:1606.01214v4}.
\bibitem[GHS20]{GHS20} E.~Gwynne, N.~Holden, X.~Sun, A mating-of-trees approach for graph distances in random planar maps, Probab.\ Theory Related Fields 177 (2020) 1043--1102, \href{https://arxiv.org/abs/1711.00723v3}{arXiv:1711.00723v3}.
\bibitem[GKMW18]{GKMW18} E.~Gwynne, A.~Kassel, J.~Miller, D.~B.~Wilson, Active spanning trees with bending energy on planar maps and SLE-decorated Liouville quantum gravity for $\kappa>8$, Comm.\ Math.\ Phys.\ 358 (2018) 1065--1115, \href{https://arxiv.org/abs/1603.09722v4}{arXiv:1603.09722v4}.
\bibitem[GM21]{GM21} E.~Gwynne, J.~Miller, Random walk on random planar maps: spectral dimension, resistance and displacement, Ann.\ Probab.\ 49 (2021) 1097--1128, \href{https://arxiv.org/abs/1711.00836v4}{arXiv:1711.00836v4}.
\bibitem[GP21]{GP19} E.~Gwynne, J.~Pfeffer, External diffusion-limited aggregation on a spanning-tree-weighted random planar map, Ann.\ Probab.\ 49 (2021) 1633--1676, \href{https://arxiv.org/abs/1901.06860}{arXiv:1901.06860}.
\bibitem[He93]{He93} X.~He, On finding the rectangular duals of planar triangular graphs, SIAM J.\ Comput.\ 22 (1993) 1218--1226.
\bibitem[Hoe12]{Hoe12} R.~Hoekzema, Generalized causal dynamical triangulations in two dimensions, Master thesis, Utrecht University (2012); cited as ref.~[22] in \cite{LR15}, not consulted.
\bibitem[Jia22]{Jia21} D.~Jia, Time-space duality in 2D quantum gravity, Class.\ Quantum Grav.\ 39 (2022) 035016, \href{https://arxiv.org/abs/2109.09638}{arXiv:2109.09638}.
\bibitem[JL13a]{JL13a} S.~Jordan, R.~Loll, Causal dynamical triangulations without preferred foliation, Phys.\ Lett.\ B 724 (2013) 155--159, \href{https://arxiv.org/abs/1305.4582}{arXiv:1305.4582}.
\bibitem[JL13b]{JL13b} S.~Jordan, R.~Loll, De Sitter universe from causal dynamical triangulations without preferred foliation, Phys.\ Rev.\ D 88 (2013) 044055, \href{https://arxiv.org/abs/1307.5469}{arXiv:1307.5469}.
\bibitem[KH97]{KH97} G.~Kant, X.~He, Regular edge labeling of 4-connected plane graphs and its applications in graph drawing problems, Theoret.\ Comput.\ Sci.\ 172 (1997) 175--193.
\bibitem[KK85]{KK85} K.~Ko\'zmi\'nski, E.~Kinnen, Rectangular duals of planar graphs, Networks 15 (1985) 145--157.
\bibitem[KMSW19]{KMSW19} R.~Kenyon, J.~Miller, S.~Sheffield, D.~B.~Wilson, Bipolar orientations on planar maps and SLE$_{12}$, Ann.\ Probab.\ 47 (2019) 1240--1269, \href{https://arxiv.org/abs/1511.04068v2}{arXiv:1511.04068v2}.
\bibitem[Lee21]{Lee21} J.~R.~Lee, Conformal growth rates and spectral geometry on distributional limits of graphs, Ann.\ Probab.\ 49 (2021) 2671--2731.
\bibitem[Lol20]{Lol20} R.~Loll, Quantum gravity from causal dynamical triangulations: a review, Class.\ Quantum Grav.\ 37 (2020) 013002, \href{https://arxiv.org/abs/1905.08669v1}{arXiv:1905.08669v1}.
\bibitem[LR15]{LR15} R.~Loll, B.~Ruijl, Locally causal dynamical triangulations in two dimensions, Phys.\ Rev.\ D 92 (2015) 084002, \href{https://arxiv.org/abs/1507.04566v1}{arXiv:1507.04566v1}.
\bibitem[MS19]{MS19} J.~Miller, S.~Sheffield, Liouville quantum gravity spheres as matings of finite-diameter trees, Ann.\ Inst.\ Henri Poincar\'e Probab.\ Stat.\ 55 (2019) 1712--1750, \href{https://arxiv.org/abs/1506.03804}{arXiv:1506.03804}.
\bibitem[Nar22]{Nar22} E.~Narmanli, \'Enum\'eration de cartes d\'ecor\'ees et marches dans le quart de plan, PhD thesis, Institut Polytechnique de Paris (2022), \href{https://theses.hal.science/tel-04095323v1}{HAL tel-04095323}.
\bibitem[Rea12]{Rea12} N.~Reading, Generic rectangulations, European J.\ Combin.\ 33 (2012) 610--623, \href{https://arxiv.org/abs/1105.3093}{arXiv:1105.3093}. See also OEIS A342141.
\bibitem[Wat93]{Wat93} Y.~Watabiki, Analytic study of fractal structure of quantized surface in two-dimensional quantum gravity, Prog.\ Theor.\ Phys.\ Suppl.\ 114 (1993) 1--17.
\end{thebibliography}
\end{document}